\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1.16in,headheight=14pt]{geometry}
\usepackage[hidelinks,pdfauthor={Nazeeh Abdul-Hadi},
pdftitle={A finite Bell test for the two-qubit Werner state at visibility 173/250}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{calculation}[theorem]{Calculation}
\theoremstyle{definition}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}
\newcommand{\sph}{S^2}
\newcommand{\vc}{v_{\mathrm c}}
\newcommand{\kg}{K_{\mathrm G}(3)}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\av}[1]{\left\langle#1\right\rangle}
\newcommand{\ph}{\frac{\mathrm d\phi}{2\pi}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\word}[1]{\texttt{#1}}
\newcommand{\zero}{h_{\rm N}}

\newcommand{\bstar}{B_*}
\newcommand{\scorelimit}{0.691999}
\newcommand{\positive}[1]{\big[#1\big]_+}
\newcommand{\inv}{^{-1}}

\newcommand{\KK}{\mathcal K}

\newcommand{\Id}{\mathrm{Id}}

\allowdisplaybreaks[1]
\title[A finite Bell test at visibility $173/250$]{A finite Bell test for the two-qubit Werner state\\ at visibility $173/250$}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\keywords{Werner state, Bell inequalities, Grothendieck constant of order three, spherical harmonics, computer-assisted proof}
\begin{document}
\begin{abstract}
We give a correlation Bell inequality violated by a single copy
of the two-qubit Werner state at visibility $173/250$ with binary
projective measurements. The coefficient matrix is integral and
has $2^{22}$ rows and columns. It is specified by three small tables
and an entry formula. The proof bounds the sign norm of a degree-eleven
spherical kernel by $0.691999$ and gives
$K_{\mathrm G}(3)>10^6/691999$. We separate the third and fifth
azimuthal moments of two responses. For large residuals in their
first moments we use a simultaneous change of latitude. For small
residuals we compare both responses with graphs, eliminate a
quadratic form on their boundaries and bound the remaining
interactions using nonnegative trigonometric polynomials.
Two arithmetic verifications accompany the proof.
\end{abstract}
\maketitle

\section{Result and normalization}\label{sec:result}

Let $\rho_v=v|\psi^-\rangle\langle\psi^-|+(1-v)I_4/4$, where
$\psi^-=(|01\rangle-|10\rangle)/\sqrt2$. On each side choose a
finite menu of binary projective measurements with unit Bloch vectors
$u_i,w_j\in S^2$. For outcomes $a,b\in\{-1,1\}$, the probabilities are
\begin{equation}\label{eq:prob}
 p(a,b\mid i,j)=\tfrac14(1-ab\,v\,u_i\cdot w_j).
\end{equation}
We use one copy per trial and keep all outcomes. For a real rectangular
matrix $M$ define
\[
 C(M)=\max_{a_i,b_j=\pm1}\bigg|\sum_{i,j}M_{ij}a_i b_j\bigg|,
 \qquad Q(M;u,w)=\bigg|\sum_{i,j}M_{ij}u_i\cdot w_j\bigg|.
\]
The real Grothendieck constant of order three is
$\kg=\sup Q(M;u,w)/C(M)$ over all finite sizes, all unit
vectors as above and all $M\ne0$. Independent fair signs give
second moment $\sum M_{ij}^2$, so the denominator is positive.

\begin{theorem}\label{th:result}
The state $\rho_{173/250}$ violates a Bell inequality of the above
form. For the integer matrix $M$ and unit directions $w_i=u_i$ of
Section~\ref{sec:finite}, with $2^{22}$ settings per side, one has
\begin{align}
 Q(M;u,u)&\ge 2^{80}\left(\frac{4196350}{4196353}\right)^2-2^{45}
             =:Q_-,\label{eq:Q}\\
 C(M)&\le \left\lfloor 2^{80}\frac{691999}{10^6}\right\rfloor+2^{45}
          =:C_+,\label{eq:C}\\
 173 Q_--250 C_+&=\frac{55991375758124702711556903012226}
                            {17609378500609}>0.\label{eq:gap}
\end{align}
Moreover $\kg>10^6/691999>1.44508879$.
\end{theorem}

For completeness, the sign products $ab\tr$ are precisely the
deterministic local correlators for fixed menus. Their convex hull
is centrally symmetric, with support function $C$. A local
stochastic response also lies in this hull, by sampling the two
lists of outcomes conditional on the shared randomness. Conversely,
a mixture of sign products giving the required correlators
$-v\,u_i\cdot w_j$ can be made unbiased by multiplying both lists
by the same independent fair sign. For two binary variables the
normalization, two means and the correlation determine their joint
law by expansion in $1,a,b,ab$. Thus this construction gives exactly
\eqref{eq:prob}. The minus sign can always be absorbed into one
list. By separation of a point from a compact convex set,
locality for these menus is equivalent to $v Q(M;u,w)\le C(M)$
for every $M$ of the corresponding size. Trivial binary projective
measurements, if allowed, just append constant outputs.

It follows, including equality, that the critical visibility for
all finite menus is $\vc=1/\kg$, as in Ac\'{\i}n, Gisin and Toner
\cite[Theorem 1]{AGT}. In particular the condition at issue is
$\kg\le250/173$. For the witness in Theorem~\ref{th:result}
one can take the Bell functional with coefficients $-M_{ij}$
on the correlators of \eqref{eq:prob}. The finite comparison gives
\[
  \frac{C(M)}{Q(M;u,u)}\le\frac{C_+}{Q_-}
         <0.69199998948<\frac{173}{250}.
\]
The stronger estimate for $\kg$ in the theorem uses a limit
through finite menus.

\subsection{Relation to other bounds}
The exact projective threshold is the subject of \cite{Zoo}.
M\'arton, Bene, Divi\'anszky and V\'ertesi \cite{IBB} use
branch-and-bound to evaluate finite sign maxima. Porto, Designolle
and Quintino \cite{Porto} give projective local models via finite
polytopes. Two further sources of comparisons are the harmonic
constructions of Marseille Team Maths \cite{MTM} and Pokutta's
finite-order bounds \cite{IOL}. Singh's perturbed spherical
transform gives $\vc<0.692388556$ \cite[Theorem 1.7]{Singh}.
At the cited revision Pokutta
gives $1.44434386422<\kg<1.445215237167$. The order-three
upper estimates $1.44514021$ in \cite{Correia} and
$1.4451349$ in \cite{Prospe} also exceed $250/173$.

Earlier work in this series gives
$0.69198527604950<\vc<0.6923157$ \cite{Band,Gain}.
The upper endpoint uses discrete results of \cite{IOL}.
Here we use the degree-eleven operator of \cite{Sphere,Sym},
the first variation and the angular inequalities from \cite{Stat},
and the polygon and positive quadrature constructions of
\cite{IOL,Sym}. No enumeration from the large dyadic searches
is an input to the present theorem. The earlier finite test in
\cite{Sym} used a bound subject to restrictions on the responses.
The essential step here is the unrestricted bound for the
spherical sign problem. Combining it with \cite{Band} gives
\begin{equation}\label{eq:interval}
 0.69198527604950<\vc<\scorelimit.
\end{equation}
We do not determine $\vc$ exactly.

\subsection{The continuous problem}
Use probability area measure $\sigma$ on $\sph$. Let $\Pi_l$ be
orthogonal projection onto the real spherical harmonics of degree
$l$. The addition theorem gives the kernel $(2l+1)P_l(x\cdot y)$
of $\Pi_l$, with $P_l(1)=1$ \cite{DLMF}. Put
\begin{equation}\label{eq:lam}
\begin{split}
 K&=\sum_{l=1,3,\ldots,11}\lambda_l\Pi_l,\qquad
 k(t)=\sum_{l=1,3,\ldots,11}(2l+1)\lambda_l P_l(t),\\
 10^8(\lambda_1,\ldots,\lambda_{11})_{\rm odd}
  &=(100000000,-67987023,49052272,-25632610,9223060,-1777802).
\end{split}
\end{equation}
The identity vector assignment has score one for $k$, because
$K$ fixes each coordinate function. Define
\[
 B(f_1,f_2)=\ip{f_1}{K f_2}_{L^2(\sigma)},\qquad
 \Lambda=\max_{|f_i|\le1} B(f_1,f_2)
\]
for real measurable responses. Flipping either response allows
an absolute value in the maximum.

\begin{theorem}\label{th:sphere}
For the operator in \eqref{eq:lam}, $\Lambda<\scorelimit$.
\end{theorem}

Existence of a maximizing pair follows from weak-star compactness
of the two unit balls and finite rank. For a hemisphere
$\zero(x)=\sgn z$, with $z$ the last coordinate,
\begin{equation}\label{eq:H}
 H=B(\zero,\zero)=\sum_l(2l+1)\lambda_l
        \left(\int_0^1P_l(z)\dd z\right)^2
  =\frac{36280087644741}{52428800000000}.
\end{equation}
In particular $0.691987755675<H<0.691987755676$. At a maximizing pair
$f_i=\sgn Kf_{3-i}$ almost everywhere by separate linear
optimization. These fields are nonzero odd spherical polynomials.
Their zero sets have area zero. We work with odd representatives.

\subsection{Strategy of the proof}
The hemisphere score is within $0.000012$ of our upper bound.
We need an estimate that stays accurate for pairs close to a
common hemisphere. After aligning the pole, we measure the loss
in the axial first moment and separate out two angular components
of that loss. Their amplitudes and one relative angle index a
family of comparisons. Each uses two reference graphs close to
the boundaries suggested by those moments. We keep the freedom
to change the signs anywhere. Near the graphs the leading effect
of these changes is a quadratic form on two circles. We eliminate
that form subject to the moment constraints and control the
remaining terms by positive averages.

The comparisons only need to cover a restricted range of the
loss. Outside it we use a necessary identity at an unrestricted
maximum, obtained by varying latitude. This allows us to use
different kernels at different first moments without changing the
maximal pair's score. The last step transfers the spherical bound
to a finite experiment. Its proof in Section~\ref{sec:finite}
can be read directly after Theorem~\ref{th:sphere}.

\section{Two complex moments}\label{sec:split}

Orient the pole along $\int x(f_1+f_2)\dd\sigma$ when this vector
is nonzero, and choose it arbitrarily otherwise. Put
\[
 s=\tfrac12-\bigg\|\int x\,\frac{f_1+f_2}2\dd\sigma\bigg\|,\qquad
 r(z)=\sqrt{1-z^2},\qquad
 x_{\rm sph}=(r(z)\cos\phi,r(z)\sin\phi,z).
\]
We reserve $x,y$ below for nonnegative amplitudes. Use the full
sphere with twice its probability measure
$\dd m=\dd z\,\dd\phi/(2\pi)$. Write
$\delta_i^0=(\zero-f_i)/2$. Define row vectors
\begin{align*}
 D_i(\phi)&=(\cos\phi,\sin\phi,(-1)^{i-1}\cos3\phi,
            (-1)^{i-1}\sin3\phi,\cos5\phi,\sin5\phi),\\
 N_i&=r(z)D_i(\phi),\qquad
 p_f=\sum_i\int N_i\tr\delta_i^0\dd m.
\end{align*}
The first two coordinates of $p_f$ vanish by orientation. The
remaining pairs are the real and imaginary parts of two complex
numbers of moduli $x,y$. Also
\begin{equation}\label{eq:axis}
 \sum_i\int z\delta_i^0\dd m=2s .
\end{equation}
Define the excess $\Delta=s-(x^2+y^2)/4$.

\begin{lemma}\label{lem:domain}
One has $\Delta\ge0$. After a common rotation about the pole, a
possible reflection and a possible exchange of the two parties,
\[
 p_f=(0,0,x,0,y\cos q,y\sin q)\tr,\qquad 0\le q\le\pi/6 .
\]
If $x\ge a\ge0,\ y\ge b\ge0$, define
$L_i=\tfrac54((-1)^{i-1}a\cos3\phi+b\cos(5\phi-q))$.
Then
\begin{equation}\label{eq:corner}
 2s\ge \tfrac54(a^2+b^2)-
 \sum_{j=1}^7\frac{(-1)^{j+1}}{2j-1}
  \left(\frac58\right)^{2j}
  \binom{2j}j\sum_{k=0}^j\binom jk^2 a^{2k}b^{2(j-k)}.
\end{equation}
\end{lemma}

\begin{proof}
Rotation by $\theta$ multiplies the two components by
$e^{3\ii\theta},e^{5\ii\theta}$. Make the first component real
and nonnegative. Exchanging parties changes its sign, and a further
rotation by $\pi/3$ restores it while shifting the other phase by
$-\pi/3$ modulo $2\pi$. Reflection changes the phase to its negative.
These symmetries preserve $s$ and the score. When a component
vanishes one may take $q=0$.

For any real $L$ at a fixed longitude,
\[
 \int_{-1}^1(z-r(z)L)\delta_i^0\dd z\ge-\tfrac12 L\arctan L.
\]
Indeed $\delta_i^0$ has the sign of $z$ and magnitude at most one.
Integrate over the interval between $0$ and $L/\sqrt{1+L^2}$
with the extremal sign. Use first $L_i$ with coefficients $x,y$
in place of $5a/4,5b/4$. Since $L\arctan L\le L^2$, angular
orthogonality gives $2s\ge x^2+y^2-(x^2+y^2)/2$.

For the stated $L_i$ the linear term is $5(ax+by)/4$.
The expansion of $L\arctan L$ ending in $L^{14}/13$ is an upper
bound for all real $L$, by integrating the finite geometric
expansion of $1/(1+t^2)$. Through degree fourteen the even moments
averaged over both parties and longitude equal those for two
independent angles. In fact, exchange cancels odd powers of the
third harmonic. Only even orders then occur in both angles, and
the first nonzero resonance requires at least $10+6=16$ factors.
Taking the two constant terms gives \eqref{eq:corner}.
\end{proof}

\subsection{Division of the proof}
Table~\ref{tab:s} specifies the two ranges. In the first column
each endpoint is included in the calculation for large excess.
\begin{table}[ht]
\centering
\caption{Latitude tests for a maximizing pair. On the first eight
intervals the test assumes $\Delta\ge d$.}\label{tab:s}
\begin{tabular}{@{}lrr@{}}
\toprule
Interval of $s$ & $d$ & Number of subintervals\\
\midrule
$[0.018,0.062]$ & $0.0185$ & 8\\
$[0.062,0.070]$ & $0.0195$ & 2\\
$[0.070,0.074]$ & $0.0204$ & 1\\
$[0.074,0.078]$ & $0.0209$ & 1\\
$[0.078,0.082]$ & $0.0216$ & 1\\
$[0.082,0.086]$ & $0.0226$ & 1\\
$[0.086,0.090]$ & $0.0235$ & 1\\
$[0.090,0.100]$ & $0.0245$ & 2\\
$[0.100,0.1545]$ & Unconditional & 13\\
\bottomrule
\end{tabular}
\end{table}

The latitude argument in Section~\ref{sec:latitude} bounds the
score by $H$ on the indicated part of each interval at a maximum.
A polygon estimate handles $s\ge0.1545$. In the complementary
case $s<0.1$ and $\Delta<d$ for the relevant row. For $s<0.018$
use $\Delta\le s<0.0185$. The next sections give a bound in this
complementary case, for any pair with the specified moments.
The calculation must allow arbitrary sign changes away from a
reference graph as well as changes on its boundary.

\section{A comparison with two graphs}\label{sec:graphs}

Fix a closed ball in the last four coordinates of $p_f$. Its
centre, padded on the left by two zeros, is $p_0\in\R^6$ and
its radius is $\rho>0$. We write $p_f=p_0+w$, with $w_1=w_2=0$
and $\norm w\le\rho$. Assume for this section that
\begin{equation}\label{eq:budgets}
 s\le 1/10,\qquad \Delta\le d .
\end{equation}
The pair $f_1,f_2$ in the comparison is odd, with $|f_i|\le1$.
Each record supplies two trigonometric polynomials
$\alpha_i(\phi)$ with $\alpha_i(\phi+\pi)=-\alpha_i(\phi)$ and
$\norm{\alpha_i}_\infty<3/2$. They define two odd reference signs
\[
 h_i=\sin\alpha_i,\qquad
 g_i(\phi,z)=\sgn(z-h_i(\phi)).
\]
Throughout the comparison the pole is held fixed, even if the mean
direction of the two $g_i$ is different. Define $p_g$ as for $p_f$ and
$s_g$ by the fixed-pole version of \eqref{eq:axis}. Then
\begin{equation}\label{eq:graph}
 s_g=\tfrac14\sum_i\av{\sin^2\alpha_i},\qquad
 p_g=\sum_i\av{D_i\tr\left(\tfrac12\alpha_i+
                                \tfrac14\sin(2\alpha_i)\right)} .
\end{equation}
Here $\av{\cdot}$ denotes the mean over $0\le\phi<2\pi$.

Let $\mathcal Y(x)$ be a row of the $78$ orthonormal real spherical
harmonics in the six degrees of \eqref{eq:lam}. The two
columns of moments $a_i=\int \mathcal Y(x)\tr g_i(x)\dd\sigma(x)$ give
the reference score $B_g=a_1\tr D a_2$, where $D$ is the
diagonal matrix of harmonic multipliers. Set
\[
 \KK=\begin{pmatrix}0&D\\D&0\end{pmatrix},\qquad
 T_1=(\mathcal Y,0,N_1),\qquad T_2=(0,\mathcal Y,N_2).
\]
The last six coordinates in these rows are shared. Let
$J:\R^6\to\R^{162}$ be their inclusion. For any $162$-vector $b$
write $b_{\rm h}$ for its first $156$ coordinates, $b_{\rm n}=J\tr b$
and $[b]_4$ for its last four. We also use $[\cdot]_4$ on six-vectors.
All norms without subscripts are Euclidean.

\subsection{Meridian coordinates}
For each party and $0\le\phi<\pi$, traverse the half great circle
\begin{equation}\label{eq:arc}
 0\le t\le\pi,\qquad z=\sin(\alpha_i+t),\qquad
 r=\cos(\alpha_i+t).
\end{equation}
Use the signed $r$ in $x_{\rm sph}$ and $N_i$. Beyond the pole
this represents longitude $\phi+\pi$. The convention is consistent
since the three angular orders in $D_i$ are odd. This arc goes
between antipodal points of the graph and has $g_i=1$ in its
interior. Except for null sets the parametrization covers the set
where $g_i=1$, and the antipodes cover the other half.
Write $u=\sin t$, $v=\cos t$ and put
\[
 \eta_i=\tfrac12(1-f_i),\qquad
 \dd\nu_i=|r|\dd t\,\frac{\dd\phi}{\pi},\qquad
 \dd\mu_i=u\eta_i\dd\nu_i .
\]
Thus $0\le\eta_i\le1$. For integrals without a party subscript,
sum over the two copies of this domain. Oddness gives
\begin{align}
 X&=\int T\tr\eta\dd\nu,\qquad X_{\rm n}=p_f-p_g=:z_0+w,\qquad
 z_0=p_0-p_g,\label{eq:X}\\
 X_{{\rm h},i}&=\int \mathcal Y(x)\tr(g_i-f_i)\dd\sigma(x),\qquad
 \int z\eta\dd\nu=2(s-s_g).\notag
\end{align}
Indeed, folding an integral of a product of two odd functions
doubles it, and $g_i-f_i=2\eta_i$ on the chosen arc.

Let $\ell\in\R^6$ be supplied by the record, and write
\[
 W_i=\mathcal Y(x)D a_{3-i}+N_i\ell,\qquad
 F=((D a_2)\tr,(D a_1)\tr,\ell\tr)\tr
\]
where $F$ denotes the stacked column, so $W_i=T_i F$. Expanding
the score and using \eqref{eq:X} gives
\begin{equation}\label{eq:exact}
 B(f_1,f_2)=B_g+\ell\tr(z_0+w)+\tfrac12 X_{\rm h}\tr\KK X_{\rm h}
                         -\int W\eta\dd\nu .
\end{equation}
The term $N_i\ell$ allows us to keep the boundary values of $W_i$
small at the prescribed moments.

\subsection{Eliminating a boundary variable}
Fix an integer $k_0\ge1$ and set
\[
 q_0(t)=v^{2k_0+1},\quad A_i(\phi)=T_i(\phi,0),\quad
 Y_i=\frac{T_i-q_0 A_i}{u},\quad
 y_i(\phi)=\int_0^\pi q_0\eta_i |r|\dd t.
\]
The quotient extends by continuity at the endpoints, since
$T_i(\phi,\pi)=-A_i(\phi)$. In particular
\[
 X=\int A\tr y\dd\omega+\int Y\tr\dd\mu,\qquad
 \dd\omega=\dd\phi/\pi\quad(0\le\phi<\pi)
\]
with the first integral again summed over the parties.

For the next bound abbreviate $r_0=\cos\alpha_i$, $h=\sin\alpha_i$
and choose $b_i\ge1/r_0$ uniformly in $\phi$. Define
\[
 J_a(u)=\int_0^u s^a(1-s^2)^{k_0}\dd s,\qquad
 P_i=\frac{v^{2k_0}(1+v^2)}{2u}
              (r_0J_0+b_i h^2 J_2)-\frac{h v^{2k_0+1}}u J_1 .
\]
Every $J_a$ is a polynomial vanishing at zero.

\begin{lemma}\label{lem:primitive}
For each party and angle,
\[
       y_i^2\le 2\int_0^\pi P_i\,u\,\eta_i |r|\dd t .
\]
\end{lemma}

\begin{proof}
Split the integral of $q_0$ at $\pi/2$. The cross term in the
square is nonpositive. On each half, square the integral of
$|q_0|\eta_i|r|$ by ordering pairs according to distance from the
nearer endpoint $0$ or $\pi$. In the inner, shorter integral,
replace $\eta_i$ by one. With $\epsilon=\sgn v$ on the half
in question,
\[
 |r|=\Big|r_0\,|v|-\epsilon hu\Big|
       \le r_0-\epsilon hu+h^2u^2/r_0 .
\]
For a nonnegative argument the inequality uses $|v|\le1$.
For the opposite sign it follows from
$(r_0-\epsilon hu)^2/r_0+r_0|v|\ge0$.
Changing variables to $u$ bounds the shorter integral by
$r_0J_0-\epsilon hJ_1+b_i h^2J_2$. Multiplying by $|q_0|$
and using $|v|\le(1+v^2)/2$ in the two nonnegative terms
gives the claimed bound.
\end{proof}

For positive $\pi$-periodic angular polynomials $\lambda_i^{\rm ang}(\phi)$ and $G_i(\phi)$
with $\lambda_i^{\rm ang} G_i\ge1$, and a scalar $\epsilon_0>0$, put
\begin{equation}\label{eq:cost}
 c_i=Y_i F-\lambda_i^{\rm ang} P_i-\epsilon_0,\qquad
 B_0=B_g+\frac1{2\epsilon_0}\int (AF)^2\dd\omega .
\end{equation}
For a fixed $\phi$ the positive part of
$-q_0 A_iF-\epsilon_0 u$ can occur on at most one half. Its
integral against $\eta_i|r|\dd t$ is bounded by
\[
 \int_0^{\pi/2}(|A_i F|\cos t-\epsilon_0\sin t)_+\dd t
 =\sqrt{|A_i F|^2+\epsilon_0^2}-\epsilon_0
 \le (A_i F)^2/(2\epsilon_0).
\]
Using $W=uY F+q_0 A F$, Lemma~\ref{lem:primitive} and
$1/G_i\le\lambda_i^{\rm ang}$ in \eqref{eq:exact} yields
\begin{equation}\label{eq:paid}
 B\le B_0+\ell\tr(z_0+w)
   +\tfrac12 X_{\rm h}\tr\KK X_{\rm h}
   -\tfrac12\int y^2/G\dd\omega-\int c\dd\mu .
\end{equation}

\subsection{A finite inverse with six constraints}
On the direct sum of the two parties' angular $L^2(\omega)$ spaces define
\[
 Ly'=\int A\tr\sqrt G\,y'\dd\omega,\qquad
 S=\diag(\KK\inv,0_{6\times6})-LL\tr,\qquad
 LL\tr=\int G A\tr A\dd\omega .
\]
Here the transpose on $L$ denotes the real Hilbert-space adjoint.

\begin{lemma}\label{lem:inertia}
Suppose $S$ has $78$ positive and $84$ negative eigenvalues.
If $U=Ly'+V$ satisfies $U_{\rm n}=0$, then
\[
 U_{\rm h}\tr\KK U_{\rm h}-\norm{y'}_2^2
                 \le V\tr S\inv V .
\]
\end{lemma}

\begin{proof}
It suffices to work on the finite-dimensional range of $L\tr$,
since the orthogonal part contributes only a negative square.
For $V=0$ we need $\Id-L_{\rm h}\tr\KK L_{\rm h}$ nonnegative
on $\ker L_{\rm n}$. Consider the block matrix
\[
 \begin{pmatrix}
 \KK\inv&0&L_{\rm h}\\
 0&0&L_{\rm n}\\
 L_{\rm h}\tr&L_{\rm n}\tr&\Id
 \end{pmatrix}.
\]
Elimination of $\Id$ shows that it is nonsingular with $84$
negative eigenvalues. Elimination of $\KK\inv$ accounts for $78$
of them. In the remaining matrix the six constraint rows have
full rank, by nonsingularity. Splitting off a complement to the
constraint kernel supplies six positive and six negative squares. In
coordinates where $L_{\rm n}=(\Id,0)$, use the cross term
$2b\tr y'_1$ to absorb all quadratic terms involving $y'_1$
by shifting $b$. The restriction to the kernel is therefore
positive definite.

For general $V$, put $p=S\inv V$ and $y'_* =L\tr p$. Then
$Ly'_*+V=(\KK\inv p_{\rm h},0)$ and the value is $p\tr V$.
Writing $y'=y'_*+\delta$ gives $L_{\rm n}\delta=0$. The mixed
terms cancel, so the homogeneous estimate proves the claim.
\end{proof}

\section{Nonnegative measures and row estimates}\label{sec:prices}

Let $E$ be a symmetric matrix with $E\succeq S\inv$ in the
quadratic form order. Only the $4\times4$ compression of $E$ to
the last four coordinates needs a separate spectral bound. Let
$\kappa\ge0$ bound its largest eigenvalue from above.

\subsection{A price for the first moment}
Let $e$ be the $162$-column with $1/\sqrt3$ in each of the two
$\sqrt3 z$ coordinates and zeros elsewhere. Then
$Te=z$, $\KK e_{\rm h}=e_{\rm h}$ and $e\tr e=2/3$.
For $0\le\theta\le1$, \eqref{eq:X} and \eqref{eq:budgets} give
\begin{equation}\label{eq:linear}
 e\tr X\le D_0+\theta p_0\tr w,\qquad
 D_0=2\big(\theta d+(1-\theta)/10-s_g\big)
              +\tfrac{\theta}{2}\big(\norm{p_0}^2+\rho^2\big).
\end{equation}
Indeed combine $s\le d+\norm{p_f}^2/4$ and $s\le1/10$,
and use $\norm w\le\rho$. For any $\tau\ge0$, add
$\tau(D_0+\theta p_0\tr w-e\tr X)$ to the right of \eqref{eq:paid}.
The last summand combines with the quadratic form as
\[
 \tfrac12 (X_{\rm h}-\tau e_{\rm h})\tr\KK(X_{\rm h}-\tau e_{\rm h})
                 -\tau^2/3 .
\]
Lemma~\ref{lem:inertia} applies with $y'=y/\sqrt G$ and
$V=\int Y\tr\dd\mu-J(z_0+w)-\tau e$.
The last six coordinates of $Ly'+V$ vanish exactly.
Consequently
\begin{equation}\label{eq:after}
 B\le B_0+\ell\tr(z_0+w)+\tau(D_0+\theta p_0\tr w)
            -\tau^2/3+\tfrac12 V\tr E V-\int c\dd\mu .
\end{equation}
We can choose $\tau$ after observing $\mu$, since \eqref{eq:after}
holds for every nonnegative value.

\subsection{A finite set of controls}
On the disjoint union of the two arc domains, take nonnegative
functions $\psi_j$ summing to one. Suppose that rows $Y_j$,
numbers $c_j$ and nonnegative columns $f_1^*,f_2^*$ satisfy,
on the domain of party $a$,
\begin{equation}\label{eq:controls}
 \left|Y\tr-\sum_j\psi_jY_j\tr\right|\le f_a^*
     \quad\text{entrywise},\qquad c\ge\sum_j\psi_j c_j .
\end{equation}
The next section constructs these bounds for the full arcs.
Let $m_j\ge\int\psi_j u\dd\nu$. Thus each mass
$\xi_j=\int\psi_j\dd\mu$ lies between zero and $m_j$.
In particular $\sum_j\xi_j=\int\dd\mu$.

Choose $\tau_0,\tau_i\ge0$ and put
\begin{align}
 v_0&=J z_0+\tau_0 e,\qquad
 D_1=D_0+e\tr E v_0-2\tau_0/3,\qquad R=e\tr E e-2/3,\notag\\
 g_0&=[\ell+J\tr E v_0+\theta\tau_0p_0]_4,\qquad
 g_1=[J\tr E e+\theta p_0]_4,\notag\\
 \bstar&=B_0+\ell\tr z_0+\tau_0D_0-\tau_0^2/3+
      \tfrac12 v_0\tr E v_0+\rho\norm{g_0}+\tfrac12\kappa\rho^2 .
 \label{eq:majorant}
\end{align}
Here is one set of sufficient error allowances. Absolute values of
vectors and matrices without a norm symbol are entrywise.
Take upper bounds
\begin{align*}
 e_b&\ge\max_a (f_a^*)\tr |Ee|,\\
 e_0&\ge\max_a\left((f_a^*)\tr|E v_0|
                      +\rho\norm{[\,|E| f_a^*\,]_4}\right),\\
 e_i'&\ge\max_a |Y_i E| f_a^*
             +\tfrac12\max_{a,b}(f_a^*)\tr |E| f_b^* .
\end{align*}
Use any lower bounds
\begin{align}
 b_j'&\le Y_j E e-e_b-\tfrac12R\tau_j,\notag\\
 c_i'&\le c_i+Y_i E v_0-e_0-\rho\norm{[E Y_i\tr]_4-\tau_i g_1}
                                         -\tau_iD_1 .
 \label{eq:rowcost}
\end{align}
There is no requirement that $R$ have a particular sign.

\begin{proposition}\label{prop:rows}
For any directed charges satisfying
$L_{ij}+L_{ji}\ge Y_i E Y_j\tr$, including the diagonal, one has
\begin{equation}\label{eq:check}
 B\le\bstar+\sum_i m_i
 \left[\sum_j m_j\positive{L_{ij}+e_i'-\tau_i b_j'}-c_i'\right]_+ .
\end{equation}
\end{proposition}

\begin{proof}
Set $\tau=\tau_0+\sum_i\tau_i\xi_i$. By \eqref{eq:controls},
$\int Y\tr\dd\mu=\sum_i\xi_iY_i\tr+\delta$, where $\delta$
is a sum over the parties of columns bounded entrywise by
$f_a^*$ times the mass on that party. For the moment omit
$\delta$ and expand \eqref{eq:after}. The constant in the
$\xi_i$ is bounded by $\bstar$ since the linear and quadratic
terms in $w$ are $g_0\tr[w]_4$ and
$w\tr J\tr E J w/2$. The coefficients linear in the $\xi_i$ are
bounded above by
\[
 -c_i-Y_i E v_0+\tau_i D_1
     +(\tau_i g_1-[E Y_i\tr]_4)\tr[w]_4 .
\]
In the quadratic terms, symmetry of $E$ gives the sum
\[
 \sum_{i,j}\xi_i\xi_j\left(
 \tfrac12Y_i E Y_j\tr-\tau_iY_j E e+\tfrac12R\tau_i\tau_j\right).
\]
For $\delta$ the mixed term with $-v_0-Jw$ costs at most
$e_0\sum_i\xi_i$. The term with $-e\sum_i\tau_i\xi_i$ costs at
most $e_b(\sum_i\tau_i\xi_i)(\sum_j\xi_j)$. Its remaining
products with $\sum_i\xi_iY_i\tr$ and with itself cost at most
$\sum_{i,j} e_i'\xi_i\xi_j$. Substitution of \eqref{eq:rowcost}
and summation over both orientations now give
\[
 B\le\bstar+\sum_i\xi_i
       \left[\sum_j\xi_j(L_{ij}+e_i'-\tau_i b_j')-c_i'\right] .
\]
First bound the inner linear forms using $0\le\xi_j\le m_j$,
then apply the same bounds to the outer sum.
\end{proof}

A useful choice assigns the fraction $u_j'/(u_i'+u_j')$ of the
interaction to row $i$, with one positive number $u_j'$ per
vertex. Thus a certificate needs only two prices per vertex,
$u_j'$ and $\tau_j$. Each arithmetic verification can round the
two directed shares differently, provided their sum bounds the
same interaction.

\section{From arcs to finitely many rows}\label{sec:grid}

We explain how to obtain \eqref{eq:controls} and the $m_j$.
The argument uses positive averages to preserve the bounds on
the masses. In particular the checks hold between all sampled
longitudes and latitudes.

\subsection{One angle}
Let $0\le l<n/2$, $d_0=n-l$ and let $a_0,\ldots,a_{d_0-1}$
be positive integers. Put
\[
 R(s)=\frac{\left|\sum_{j=0}^{d_0-1}a_j e^{\ii js}\right|^2}
                   {\sum_{j=0}^{d_0-1}a_j^2}
     =\sum_{|k|<d_0}\beta_{|k|}e^{\ii ks}.
\]
The coefficients are autocorrelations divided by their zero-lag
value. Thus $0<\beta_k\le1$ for $0\le k<d_0$ and $\beta_0=1$.
Use nodes $s_j=2\pi(j+\delta)/n$ with $0\le j<n$. For $|k|\le l$
discrete orthogonality gives
\begin{equation}\label{eq:filter}
 \sum_j\frac{R(s-s_j)}{n}\frac{e^{\ii ks_j}}{\beta_{|k|}}
    = e^{\ii ks}.
\end{equation}
Indeed, any competing frequency would differ by at least $n$ and
have absolute value at least $n-l=d_0$. In particular the
nonnegative weights sum to one. The verifiers take the $a_j$ close
to $10^6\sin(\pi(j+1)/(d_0+1))$. Their exact choice is free.

\subsection{Two angles}
The functions $Y$ and $c$ are periodic in $\phi$ and $2t$, each
with period $2\pi$ in the stated argument. They satisfy
\[
       f(\phi+\pi,t)=f(\phi,\pi-t).
\]
Indeed the point in \eqref{eq:arc} is the same under this
replacement, and the endpoint row and $q_0$ both change sign.
The angular prices have only even orders. The identity also holds
for $|r|u$, while $\eta$ is extended by the same reflection.
Hence we can equally use $0\le\phi<2\pi$ with measure
$\dd\phi/(2\pi)$ and reduce the reflected controls in pairs.

Use \eqref{eq:filter} in $\phi$ with parameters $(2p,l,0)$
and in $2t$ with $(n,j_0,1/2)$ in the order
(number of nodes, retained degree, shift). Denote the two
autocorrelation sequences by $\beta,\gamma$. For
$f=\sum_{a,b}\widehat f_{ab}e^{\ii(a\phi+2bt)}$ take the
controls
\begin{equation}\label{eq:grid}
 f_{ik}=\sum_{|a|\le l,\,|b|\le j_0}
 \frac{\widehat f_{ab}e^{\ii(a\phi_i+2bt_k)}}
      {\beta_{|a|}\gamma_{|b|}},\qquad
 \phi_i=i\pi/p,\quad t_k=(k+1/2)\pi/n .
\end{equation}
They give the truncated polynomial as a convex combination
by \eqref{eq:filter}. Use the sum of absolute omitted coefficients
and the maximum error in computing a control to bound the
difference from the full function, separately for each coordinate.
An additional uniform error in approximating the function by the
input Fourier polynomial is added directly. In particular, if
$\widetilde c_j$ are the computed cost controls and $\varepsilon_c$
is the total uniform error, take $c_j=\widetilde c_j-\varepsilon_c$
in \eqref{eq:controls}, since the weights sum to one.
The weights $\psi$
are the products of the two nonnegative weights in
\eqref{eq:filter}, summed over reflected pairs
$(i,k),(i+p,n-1-k)$. The two controls in each pair agree by
reflection. One can impose this symmetry by averaging the two
polynomials related by reflection before taking controls.
The rows left to check number $2pn$ for the two parties together.

For each party and representative $(i,k)$ define
\begin{align*}
 A_i'&=\sum_{|a|<2p-l}\beta_{|a|}
      \widehat{e^{2\ii\alpha}}(a)e^{\ii a\phi_i},\\
 L_j&=\int_0^\pi \sin t\,e^{-2\ii jt}\dd t=\frac2{1-4j^2},\\
 R_k'&=\sum_{|b|<n-j_0}\gamma_{|b|}L_b e^{2\ii bt_k},
 & R_k''&=\sum_{|b|<n-j_0}\gamma_{|b|}L_{b-1}e^{2\ii bt_k}.
\end{align*}
Cauchy--Schwarz with measure $\psi u\dd t\,\dd\phi/(2\pi)$ gives
the sufficient cap
\begin{equation}\label{eq:cap}
 m_{ik}=\frac1{pn}
 \sqrt{\frac{R_k'}2\left(R_k'+\Re(A_i'R_k'')\right)}.
\end{equation}
To see this, integrate the constant and $r^2$ in that measure,
using $r^2=(1+\cos(2t+2\alpha))/2$. The reflection doubles the
integral for one control. Formula \eqref{eq:cap} uses the entire
support of both filters, even when \eqref{eq:grid} retains fewer
orders. Rounding $m_{ik}$ upwards is allowed.

\subsection{Computing the meridian polynomials}\label{sec:radial}
In latitude angle $\theta$ a normalized harmonic of degree $l$
and order $m$ has radial factor
\begin{equation}\label{eq:radial}
 p_{lm}(\theta)=
 \sqrt{(2l+1)(2-\mathbf1_{m=0})\frac{(l-m)!}{(l+m)!}}\,
 (-1)^m\cos^m\theta\,P_l^{(m)}(\sin\theta).
\end{equation}
Here the superscript means differentiation. Use the longitude
factors $\cos m\phi,\sin m\phi$, omitting the sine at zero.
With the signed cosine this also gives the correct values beyond
the pole. Each radial factor, including $\cos\theta$ in $N_i$,
has only the odd frequencies between $-11$ and $11$. For the
reference moments subtract from the hemisphere moments the
longitude average of the corresponding angular factor times
$\int_0^{\alpha_i}p_{lm}(\theta)\cos\theta\dd\theta$.
This follows directly from $\dd z=\cos\theta\dd\theta$.
For a frequency $j$ the primitive of $e^{\ii j\theta}$ vanishing
at zero is $(e^{\ii j\theta}-1)/(\ii j)$ for $j\ne0$, and
$\theta$ for $j=0$. Thus the required angular calculations use
only the powers $e^{\ii j\alpha_i}$ through $|j|=12$ and
$\alpha_i$ itself. For $LL\tr$ one needs powers through $22$.

For $Y$ the meridian calculation uses
\[
 \frac{e^{\ii jt}-\cos^{2k_0+1}t}{\sin t}
    =\frac{e^{\ii jt}-\cos t}{\sin t}
       +\cos t\sin t\sum_{a=0}^{k_0-1}\cos^{2a}t .
\]
For $j=2m+1>0$ the first quotient equals
$\ii(1+2\sum_{b=1}^m e^{2\ii bt})$. Use conjugation for
negative $j$. There is no division by a small $\sin t$ in the
computation. Both quotients combined have degree at most
$\max(k_0,5)$ in $2t$, while the primitive terms in $P_i$
have degree at most $2k_0+2$. The product formulas remain valid
for $t=0,\pi$ by continuity.

\subsection{Covering the amplitudes and phase}\label{sec:cover}
For a box $a\le x\le A,\ b\le y\le B$, a proof of
\eqref{eq:corner} with right side at least $1/5$ discards the
whole box. So does $a^2+b^2\ge2/5$. On the remaining boxes
the required bound on $\Delta$ depends on the amplitudes.
For a row $[s_-,s_+]$ of Table~\ref{tab:s} with threshold $d$,
a pair with $s\ge s_-$ and $\Delta<d$ must satisfy
\[
 x^2+y^2>4(s_--d).
\]
We may therefore take the largest $d$ over the first eight rows
for which $A^2+B^2>4(s_--d)$, always including $0.0185$.
A record using a larger $d$ remains valid.

Suppose a record has centre $(a',0,b'\cos q',b'\sin q')$ in the
last four coordinates. After an additional common rotation by
$\psi$, the squared distance to the centre is at most
\[
 (x-a')^2+(y-b')^2+9a'x\psi^2+b'y(5\psi+q-q')^2,
\]
by $2-2\cos t\le t^2$. In the last two terms replace $x,y$ by
$A,B$ and minimize over $\psi$. The coefficient of $(q-q')^2$
is then
\begin{equation}\label{eq:phase}
     \frac{9a'A\,b'B}{9a'A+25b'B},
\end{equation}
taken as zero if either product vanishes. Maximizing the first
two squares at endpoints gives an interval of phases certified
by this record for the entire box. The union must contain
$[0,\pi/6]$. This last rotation is allowed since the score and both
constraints in \eqref{eq:budgets} are rotation invariant.

The first calculation subdivides $[0,0.64]^2$ into rectangles.
The second uses triangles. For a triangle one can maximize the
original squared-distance bound, for fixed $\psi$, at the three
vertices since the function is convex in $(x,y)$. Use the same
minimizer of the quadratic with $A,B$ in place of $x,y$ at all
three vertices. This gives a separate quadratic in $q-q'$ for
each vertex. Also, the largest $x^2+y^2$ on the triangle occurs
at a vertex.

Both calculations use an integer phase scale $10^9$ and test
through $523599000$ units, above $\pi/6$. For a centre stored in
Cartesian coordinates, each verifies a polar approximation and
subtracts its error from the radius. The first rounds $b'$ down
to a multiple of $10^{-9}$ and verifies the total Cartesian error
of at most $8$ units with the Taylor series for sine and cosine.
In the other, for a stored second pair $(c,d')$, $c\ge0$ and
$5|d'|\le3c$ are checked. For $c>0$ the first $40$ terms of
$\arctan(d'/c)$ have error at most $(3/5)^{81}/81$.
Floors in these terms at scale $2^{64}$ and conversion to
nanoradians give less than two units of phase error. Along with
the radius rounding, four units of Cartesian allowance suffice.
At $c=0$ the phase is immaterial. All interval endpoints are
rounded inwards by integer square roots. Each terminal rectangle
or triangle is either discarded or covered in full.

\subsection{The finite verification}\label{sec:atlas}

\begin{calculation}\label{calc:atlas}
The records in \word{charts.bin} cover all triples $(x,y,q)$
required in Section~\ref{sec:cover}. For each record the matrix
$S$ of Lemma~\ref{lem:inertia} has inertia $(78,84)$, and the
right side of \eqref{eq:check} is strictly below $\scorelimit$.
\end{calculation}

\begin{proof}
The two subdivisions use \word{cover.py} and \word{triangles.py}.
The first verifies the phase intervals on rectangles using
\eqref{eq:phase}. The second uses the three vertex tests.
Both start with the entire square, bound the amplitudes using
Lemma~\ref{lem:domain} and check the applicable thresholds from
Table~\ref{tab:s}. Each comparison then uses the actual centre
and radius in the corresponding record.
The $654$ records give $4\,565\,870$ control rows in total.
Both programs check all $19\,155\,445\,037$ unordered pairs
within the records, including the diagonal. The radii range
from $0.012979$ to $0.049275$. The rectangle subdivision ends
in $11\,380$ leaves and the triangle calculation visits $23\,138$
nodes. Both reach depth $15$.
The individual checks in Appendix~\ref{app:atlas} use distinct
Fourier, inverse and charge calculations. Both verify the
comparison for each record against the rational threshold
$691999/10^6$. No optimization residual is accepted as a bound.
\end{proof}

\subsection{Finding the records}
We give some context for the choice of coordinates and certificates.
At a hemisphere, perturbations of the two boundaries interact
through the kernel restricted to the equator. The third harmonic
in the difference of the responses and the fifth in their sum
are difficult to control together \cite{Stat}. Fixing these
moments and the two transverse first moments leaves a better
conditioned quadratic form. Taking the radial factor $r$ in all
three pairs has two uses. It gives exact moment charges from
$\varrho$ in Section~\ref{sec:latitude} and makes the terms
linear in the signed radius along the rotated arcs.

For trial centres we solved the equations $W_i(\phi,0)=0$ and
$p_g=p_0$ on finite angular grids by Newton iteration and truncated
the Fourier series of the resulting latitude angles. The free
prices $\lambda_i^{\rm ang}$ were initialized from a fraction
of the height derivative of $W_i$ at the graph. The truncation
and the resulting boundary residual are charged explicitly in the
proof. Given trial rows, we chose prices from estimates of which
positive contributions in \eqref{eq:check} could use the available
mass. We increased the relative weight of a row when its charge
was too high, thereby moving some of its paired charge to other
rows. We selected centres using the metric bound of
Section~\ref{sec:cover} and added records where the certified
radii left gaps. These choices are only a way to obtain finite
data. In particular there is no assumption that a maximizing
response has a boundary that is a graph.

\section{Excluding large residuals by latitude variations}\label{sec:latitude}

This section treats the first eight rows of Table~\ref{tab:s} when
$\Delta\ge d$, as well as the whole last row. The argument extends
the latitude tests of \cite{Stat} by putting a price on the
third and fifth angular moments. We give the reduction including
the signs and normalization of these two terms.

\subsection{A stationary identity}
For an odd Lipschitz function $V$ vanishing at $0,\pm1$ and
piecewise smooth on $(-1,1)$, put
\begin{equation}\label{eq:velocity}
 k_V(x_1,x_2)=k(x_1\cdot x_2)+
    \sum_{i=1}^2\partial_{z_i}\big(V(z_i)k(x_1\cdot x_2)\big),
\end{equation}
where $z_i$ denotes the last coordinate of $x_i$ and longitudes
are fixed. Write $K_V$ for this kernel operator and $B_V$ for
the resulting score. At a positive maximizing pair for $K$,
\[
 \int f_1\,\partial_z(VK f_2)\dd\sigma
    =\int\partial_z(V|Kf_2|)\dd\sigma=0 .
\]
The factors in latitude are absolutely continuous and the boundary
values of the product vanish. The other variable gives the same
identity. Thus $B_V=B$ for every such $V$ at a maximizer. Also,
for $F_{\rm N}=K\zero$ one has
$K_V\zero=F_{\rm N}+(V F_{\rm N})'=:F_V$, since the derivative
in the integrated variable gives no boundary term on either
hemisphere. In particular $B_V(\zero,\zero)=H$.

Use the upper hemisphere with probability measure
$\dd\lambda=\dd z\,\dd\phi/(2\pi)$ and put
$\eta_i=(1-f_i)/2$, $a_\pm=(\eta_1\pm\eta_2)/\sqrt2$ there.
The kernel is odd in each variable. Odd extension gives
\begin{align}
 s&=\int z(\eta_1+\eta_2)\dd\lambda,\qquad
 0=\int r(z)e^{\ii\phi}(\eta_1+\eta_2)\dd\lambda,\notag\\
 (B_V-H)/2&=\sum_{\epsilon=\pm1}\epsilon\ip{a_\epsilon}{K_Va_\epsilon}
               -\int F_V(\eta_1+\eta_2)\dd\lambda .
 \label{eq:north}
\end{align}
Both variables of the quadratic forms now use $\lambda$.

\subsection{Pricing the radial term}
Use the rational substitution $z=2t/(1+t^2)$, so
$r(z)=(1-t^2)/(1+t^2)$ for $0\le t\le1$.
Append two copies of each endpoint to the ten distinct knots
of a record to obtain $t_0,\ldots,t_{13}$ in nondecreasing order.
Write $B_{i,j}(t)$ for the normalized B-splines defined by
$B_{i,0}=\mathbf1_{[t_i,t_{i+1})}$ and
\[
 B_{i,j}=\frac{t-t_i}{t_{i+j}-t_i}B_{i,j-1}
      +\frac{t_{i+j+1}-t}{t_{i+j+1}-t_{i+1}}B_{i+1,j-1}.
\]
Omit zero-denominator terms and use left limits at $1$. Put
\begin{align*}
 h_i&=1+t_{i+1}t_{i+2},\qquad b_i=\frac{h_i B_{i,2}}{1+t^2},\\
 \zeta_i&=(t_{i+1}+t_{i+2})/h_i,\qquad
 \varrho_i=(1-t_{i+1}t_{i+2})/h_i,\qquad 0\le i\le10 .
\end{align*}
Thus $b\ge0$, $\mathbf1\tr b=1$, $\zeta\tr b=z$ and
$\varrho\tr b=r$. These are checked as polynomial identities on
each span. Each angular vector $x^a$ below has eleven components.
For parties $a=1,2$, define
\[
 x^a=\int_0^1 b(z)\eta_a(z,\phi)\dd z,\qquad
 X_m^\epsilon=\int_0^{2\pi}\frac{x^1+\epsilon x^2}{\sqrt2}
                   e^{-\ii m\phi}\ph,\qquad X=X_0^+ .
\]
Let $U_i$ be certified upper bounds on $\int_0^1 b_i\dd z$.
Thus $0\le x_i^a\le U_i$, $X\ge0$ and
\begin{equation}\label{eq:moments}
 \zeta\tr X=s/\sqrt2,\quad \varrho\tr X_1^+=0,\quad
 x=2\sqrt2|\varrho\tr X_3^-|,\quad y=2\sqrt2|\varrho\tr X_5^+|.
\end{equation}
The last two factors of $2$ account for both hemispheres in
$\dd m$ of Section~\ref{sec:split}.

Each record specifies a continuous velocity
$V=z(1-z^2)P(t)$ on $[0,1]$, with a Bernstein polynomial $P$
of degree $22$ in the local coordinate on each span. Extend $V$
oddly. The expression $V'=(1-3z^2)P+t r P'$ shows it is
Lipschitz. The first test, with $\gamma>0$ and
$\delta,\kappa_0\ge0$, is
\begin{equation}\label{eq:force}
 F_V\ge c\tr b+(\gamma+\delta)z+
                   \kappa_0 b_0(z)\int_0^z b_0(w)\dd w .
\end{equation}
Here $c$ is a record-specific column. Inserting $\eta_a(w)\le1$
in the inner integral only reduces the last term. Doing the same
for $\delta z=\delta\int_0^z1\dd w$ gives
\begin{equation}\label{eq:tax}
 \int_0^1 F_V\eta_a\dd z\ge c\tr x^a+(x^a)\tr T x^a+
                   \gamma\int_0^1 z\eta_a^2\dd z,\qquad
 T=\tfrac12(\delta\mathbf1\mathbf1\tr+\kappa_0 e_0e_0\tr).
\end{equation}
Here $e_0$ selects the first radial component. The squares follow
by integration over the two orders of a pair of points.

\subsection{A bound in each angular order}
For $0\le m\le11$ write the $m$th complex Fourier coefficient
of $k$ in the longitude difference as $q(z)\tr A_m q(w)$.
A six-dimensional radial basis $q$ suffices, with $z,z^3,\ldots,z^{11}$
for even $m$, and $r$ times $1,z^2,\ldots,z^{10}$ for odd $m$.
Equation \eqref{eq:radial} gives the rational coefficient matrix
after multiplication of the normalization constants. For $m>0$
each of the orders $m,-m$ receives half the coefficient of the
cosine. Define
\[
 \Phi=\binom{q}{(Vq)'},\qquad
 L_m=\begin{pmatrix}A_m&A_m\\A_m&0\end{pmatrix}.
\]
By \eqref{eq:velocity} the corresponding coefficient of $k_V$
is $\Phi(z)\tr L_m\Phi(w)$.

Fix $m,\epsilon$ and let $a(z)$ now be the $m$th Fourier coefficient
of $a_\epsilon$. Write $x_m=X_m^\epsilon$ and put
\[
 b_*=\begin{pmatrix} b_1\\ \vdots\\ b_{10}\\
                \Phi-b_0\Phi(0)\end{pmatrix},\quad
 w=\int_0^1 b_* a\dd z,\quad
 G_*=\int_0^1\frac{b_* b_*\tr}{\gamma z}\dd z,\quad
 Y=\Phi(0)(x_m)_0+w_\Phi ,
\]
where $w_\Phi$ consists of the last twelve entries of $w$.
Since $b_*$ vanishes at least linearly at $z=0$, $G_*$ exists.
For a positive definite $\bar G\succeq G_*$, Cauchy--Schwarz
applied to $b_*\tr\bar G\inv w$ gives
$w^*\bar G\inv w\le\gamma\int_0^1 z|a|^2\dd z$.
The matrix tests assert
\begin{equation}\label{eq:modal}
 \epsilon Y^* L_m Y-w^*\bar G\inv w-x_m^*T x_m
                       \le x_m^* R_m^\epsilon x_m .
\end{equation}
In this test $(x_m)_0,w$ are free and the first ten entries of
$w$ give the other entries of $x_m$. For $m=1,\epsilon=+1$
only, impose $\varrho\tr x_m=0$. For $m\ge12$ omit the harmonic
term and its twelve coordinates. Use conjugation for negative
indices.

\subsection{Integrating the angular estimates}
For a record of period $P=36$ or $72$ take the angular moving
averages $u_i^a$ of $x_i^a/U_i$ over a centred arc of width
$2\pi/P$. The multipliers are
$\mu_m=\sin(\pi m/P)/(\pi m/P)$ with $\mu_0=1$. Write
$a\oplus e$ for the action on the two parties of the identity
($e=0$) or exchange ($e=1$). Form
\[
 Z_{iepj}=\sum_a\int u_i^a(\phi)
       \frac{u_j^{a\oplus e}(\phi+2\pi p/P)+
             u_j^{a\oplus e}(\phi-2\pi p/P)}{2}\ph .
\]
The common origin is integrated over the full circle. Two
inequalities suffice to price these products. For signed
coefficients $Y_{iepj}$ with $i,e,p$ fixed,
\begin{equation}\label{eq:line}
 \sum_jY_{iepj}Z_{iepj}\le\frac{\sqrt2 X_i}{U_i}
                \int_0^1\left(\sum_jY_{iepj}b_j/U_j\right)_+\dd z .
\end{equation}
Indeed the shifted responses inside the sum over $j$ have the
same averaging interval and lie in $[0,1]$. Use this bound at
each height before integrating $u_i^a$. Also,
\begin{equation}\label{eq:triangle}
 Z_{iepj}+Z_{ifqk}-Z_{j,e\oplus f,p-q,k}
                          \le\sqrt2 X_i/U_i .
\end{equation}
This uses $ab+ac-bc\le a$ on the unit cube \cite{Padberg}, which
follows by separate affinity and the values at the corners.
Translate the common integration variable in the last product.
The two shifts are reflected together, preserving their difference
up to sign.

Add the rows of \eqref{eq:line} and nonnegative multiples of
\eqref{eq:triangle}. Call the total coefficient of $Z_{iepj}$
on the left $W_{iepj}$ and the upper bound on the right
$\sqrt2\sum_i h_i' X_i/U_i$. Thus $h_i'$ includes the integrals
in \eqref{eq:line} and all triangle weights anchored at $i$.
Set
\[
 S_m^\epsilon=\mu_m^2\sym
       \left[\frac{\sum_{e,p}W_{iepj}\epsilon^e\cos(2\pi mp/P)}
                   {U_i U_j}\right]_{ij},\qquad
 \sym A=(A+A\tr)/2 .
\]
Exchange is diagonal in the two party channels. Parseval gives
\begin{equation}\label{eq:sum}
 \sum_{m\in\mathbb Z,\epsilon=\pm1}
 (X_m^\epsilon)^*S_m^\epsilon X_m^\epsilon
                         \le\sqrt2\sum_i h_i' X_i/U_i .
\end{equation}

\subsection{The two penalties}
The matrices in \eqref{eq:modal} use a symmetric $N_0$,
a nonnegative diagonal $\Gamma$ and a scalar $\lambda\ge0$
unrelated to the spectral multipliers. Take $R_0^+=N_0$ and
elsewhere set
\begin{equation}\label{eq:penalty}
 R_m^\epsilon=S_m^\epsilon+\Gamma+
  \lambda\varrho\varrho\tr
  \mathbf1_{\{(|m|,\epsilon)=(3,-1)\ \text{or}\ (5,+1)\}} .
\end{equation}
This last term has no periodic repetitions. Its sum in
\eqref{eq:modal} over both signs of the two frequencies is
\[
 \lambda(x^2+y^2)/4=\lambda(s-\Delta)\le\lambda(s-d).
\]
For the last row of Table~\ref{tab:s} set $\lambda=0$.

The checks for $|m|\ge12$ are finite. Within a residue pair
$\pm m\bmod P$ the matrix before multiplication by $\mu_m^2$
is fixed, as is the parity. Among the indices $m\ge12$ in a
nonzero residue pair the largest multiplier squared occurs at
the smallest such $m$, which is at most $P-1$. The comparison
at zero multiplier follows from positivity of $T,\Gamma$ and
$\bar G$. Hence all other orders follow by convexity.
In particular the tests at the higher representatives of
$1,\ldots,11$ use neither the exceptional constraint nor the
additional penalties.

Summing \eqref{eq:modal} and using \eqref{eq:tax}, \eqref{eq:sum}
and $(x_i^a)^2\le U_i x_i^a$ gives
\begin{align}
 (B_V-H)/2&\le X\tr (N_0-S_0^+-\Gamma)X-\sqrt2\,g\tr X
                                  +\lambda(s-d),\label{eq:mean}\\
 g_i&=c_i-h_i'/U_i-\Gamma_{ii}U_i .\notag
\end{align}
For a record with centre $a>0$ use $1/s\ge 2/a-s/a^2$ and set
\begin{align*}
 \widetilde g(s)&=g-\lambda\big(1-d(2/a-s/a^2)\big)\zeta,\\
 M(s)&=s(\Gamma-N_0+S_0^+)+\zeta\widetilde g(s)\tr+
                                    \widetilde g(s)\zeta\tr .
\end{align*}
By \eqref{eq:moments} the right side of \eqref{eq:mean} is at
most $-X\tr M(s)X/s$. For adjacent nodes $s_1,s_2$ of one row
of Table~\ref{tab:s}, combine the two estimates with weights
$1-t,t$, where $s=(1-t)s_1+ts_2$. A tangent centre $a$
need not coincide with its node. The two records use identical
radial functions and the same $d$ on the interval. The combined
matrix has quadratic Bernstein controls
\begin{equation}\label{eq:bern}
 M_1(s_1),\qquad \tfrac12(M_1(s_2)+M_2(s_1)),\qquad M_2(s_2).
\end{equation}
From each control we subtract a supplied entrywise nonnegative
symmetric matrix and check positivity of the remainder. Since
$X\ge0$, the combined bound gives $(B-H)/2\le0$ at a maximizer.
The estimate holds throughout each closed interval, including
the shared endpoints at which $d$ changes.

\subsection{The small first-moment estimate}\label{sec:polygon}

We include the check at $s\ge0.1545$, using the polygon construction
of Pokutta \cite{IOL} with the weights of \cite{Sym}.
For each of the thirteen records of \word{polygons.json} take two
words $a,b$ on a $2r$-gon, with $a_{j+r}=-a_j$ and
$b_{j+r}=-b_j$. For $e=0,1$ the statistics are
\begin{equation}\label{eq:words}
 \frac{1}{2r}\sum_{j=0}^{r-1}(a_j a_{j+k}+b_j b_{j+k}),
 \qquad
 \frac{1}{2r}\sum_{j=0}^{r-1}(a_j b_{j+k}+b_j a_{j+k+e}).
\end{equation}
The first $\lfloor(r-1)/2\rfloor$ weights apply to the first
statistic starting with $k=1$. The other weights apply to the
second starting with $k=0$. The letters \word{b}, \word{d}
specify $e=0,1$, respectively. The letter \word{s} uses the first
statistic alone. The statistics are separately affine in every
free letter, so it suffices to maximize over sign words.

Apply a Haar-uniform rotation in $\operatorname{SO}(3)$ to a
fixed great-circle polygon and its copy displaced in that circle by
$e\pi/(2r)$. Read the first response on the rotated polygon and
the second on its rotated copy.
For each sign channel $\epsilon$ let $w_l^\epsilon$ be the weighted
sum obtained by substituting
\[
 P_l(\cos(k\pi/r)),\qquad
 \epsilon P_l\big(\cos((k+e/2)\pi/r)\big)
\]
into \eqref{eq:words}, and adding the constant offset
$5585520/10^8$. All stored weights have divisor $10^8$.
The thirteen maxima plus the offset sum to
$53279524261/96096000000$. Both checks verify
\begin{equation}\label{eq:spectral}
 \epsilon\lambda_l\le w_l^\epsilon+
      \frac{38392636}{10^8}\mathbf1_{\{l=1,\epsilon=+1\}}
                 \qquad(l\text{ odd}).
\end{equation}
Here $\lambda_l=0$ above degree eleven. The first calculation
enumerates by Gray order, the second by cyclic representatives and
Hamming distances. The integer sums have modulus at most
$4r^2 10^8$ with $r\le22$.

For two points of inner product $t$ the rotation-averaged product
of responses $f,g$ equals $\sum_l P_l(t)\ip{\Pi_l f}{\Pi_l g}$.
This follows from the addition theorem and approximation in $L^2$,
since both marginals are uniform. Weight \eqref{eq:spectral} by
$\norm{\Pi_l((f_1+\epsilon f_2)/2)}_2^2$ and sum. These norms
squared sum to at most one, and the offset is positive. We obtain
\begin{equation}\label{eq:old}
 B\le\frac{53279524261}{96096000000}
          +\frac{38392636}{10^8}\,3(1/2-s)^2 .
\end{equation}
For $s\ge0.1545$ the right side is below $0.691928761<H$.
The verification of the infinite sequence in \eqref{eq:spectral}
is described in Appendix~\ref{app:latitude}.

\begin{calculation}\label{calc:stationary}
The $32$ velocity records in \word{laws.json} satisfy
\eqref{eq:force}, \eqref{eq:modal} and the nonnegative-form
test \eqref{eq:bern} on all $30$ subintervals of Table~\ref{tab:s}.
The polygon records give \eqref{eq:old}.
\end{calculation}

\begin{proof}
The two calculations of Appendix~\ref{app:latitude} use
$109030$ triangle weights in the first group and $54529$ in the
second. The first checks $1728+1092$ frequency matrices, the
second $2592+1512$, in addition to the Gram matrices, charge
bounds and the three controls for each subinterval. The two
records at $s=0.1$ belong to different groups. This is why the
number of records is two greater than the number of subintervals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sphere}]
Choose a positive maximizing pair, oriented as in
Section~\ref{sec:split}. Calculation~\ref{calc:stationary}
and \eqref{eq:mean}--\eqref{eq:old} show that in the large-excess
or small first-moment cases its score is at most $H<\scorelimit$.
In the other cases $s<0.1$ and the rule in
Section~\ref{sec:cover} applies. By Calculation~\ref{calc:atlas},
one of the comparisons \eqref{eq:check} then has right side
strictly below $\scorelimit$. This proves the claim for the
maximum, hence also for arbitrary bounded responses.
\end{proof}

\section{A finite integer inequality}\label{sec:finite}

This section specifies every setting and every matrix entry.
It needs only the conclusion of Theorem~\ref{th:sphere} from
the sign calculation. The positive polynomial and quadrature
step follows \cite{IOL,Sym}. We include the integer rounding to
give a matrix on which even a single entry can be recovered
without numerical integration.

\subsection{The positive transfer}
For an integer $N\ge8$ let
\[
 v_j=(N-j)_+,\qquad
 F_N(t)=\sum_{j=0}^{N-1}(2j+1)v_jP_j(t),\qquad
 Z_N=\sum_{j=0}^{N-1}(2j+1)v_j^2 .
\]
The kernel $F_N^2/Z_N$ is nonnegative with integral one in
either variable on the probability sphere. Write
\[
 b_l=\frac1{2Z_N}\int_{-1}^1 F_N(t)^2 P_l(t)\dd t .
\]
Using the recurrence for $tP_j$ and orthogonality gives
\begin{equation}\label{eq:tap}
 Z_N=\frac{N(N+1)(N^2+N+1)}6,\qquad
 1-b_1=\frac{\sum_{j\ge0}(j+1)(v_j-v_{j+1})^2}{Z_N}
       =\frac{3}{N^2+N+1}.
\end{equation}

Use the $N$ roots of $P_N$ in the height coordinate and $2N$
equally spaced longitudes. The Gauss--Legendre rule with
probability normalization and the uniform longitude rule integrate
all spherical polynomials of degree at most $2N-1$ exactly.
For a Cartesian monomial all nonconstant angular orders disappear.
Every surviving power of the planar radius is even, giving a
polynomial in height of degree at most $2N-1$. The usual
Gauss--Legendre weights follow from orthogonality
\cite[Sections 3.5 and 18.9]{DLMF}.

Let $q_i$ be the full-grid probability weights and $u_i$ the
directions for the moment. Given signs $a_i$, the function
\[
 f(x)=\sum_i q_i a_i F_N(x\cdot u_i)^2/Z_N
\]
has absolute value at most one, by the quadrature identity of
degree $2N-2$. Use an independent list of signs to form $g$
in the same way. The addition theorem shows that $B(f,g)$
is the signed score of the full-grid matrix with entries
$q_i q_j k_N(u_i\cdot u_j)$, where
\begin{equation}\label{eq:kn}
 k_N(t)=\sum_{l=1,3,\ldots,11}(2l+1)\lambda_l b_l^2 P_l(t).
\end{equation}
This bounds its absolute sign maximum by $\Lambda$. The coordinate
score is exactly $b_1^2$ by applying quadrature in both variables
to the kernel times the dot product, of degree at most $12$ in
each variable.

From here on take $N$ even. Retain only the positive heights,
doubling the weights to $\omega_i=2q_i$. Each assignment extends
antipodally to the full grid and gives the same score, by oddness
of $k_N$. The vector score is unchanged as well. Thus for the
$N^2$ by $N^2$ matrix
\begin{equation}\label{eq:ideal}
 M^0_{ij}=\omega_i\omega_j k_N(u_i\cdot u_j)
\end{equation}
we have $C(M^0)\le\Lambda$ and $Q(M^0;u,u)=b_1^2$. Letting
$N$ increase through even integers gives $\kg\ge1/\Lambda$
by \eqref{eq:tap}. The strict inequality of Theorem~\ref{th:sphere}
therefore gives the last assertion of Theorem~\ref{th:result}.

\subsection{Settings and integer coefficients}
Now fix $N=2048$. In zero-based order, write
$i=2Na+j$ with $0\le a<N/2$ and $0\le j<2N$.
Let $z_a$ be the positive zeros of $P_N$ in decreasing order.
With $r_a=\sqrt{1-z_a^2}$ the exact choices on both sides are
\begin{align}
 u_i&=\left(r_a\cos(\pi j/N),r_a\sin(\pi j/N),z_a\right),\notag\\
 \omega_i&=\frac{1-z_a^2}{N^3P_{N-1}(z_a)^2}.
 \label{eq:directions}
\end{align}
Here $\omega_i$ denotes the quadrature weight. Bob uses
the same unit vectors as Alice. The weights in \eqref{eq:directions}
include the factor of two for the retained half. There is no
conditional selection of outcomes or trials.

Write $S_0=2^{128}$, $T_0=2^{80}$. The three integer tables in
\word{matrix.json} specify approximations with absolute errors
at most $1/S_0$ after division by $S_0$. They give
\begin{enumerate}
\item $z_a,r_a,\omega_i$ in each latitude row, following an auxiliary
root-isolation integer,
\item $\cos(\pi j/N)$ for $0\le j\le N/2$, extended by evenness,
period $2N$ and sign change on a shift by $N$,
\item the six coefficients of $k_N$ in increasing odd powers.
\end{enumerate}
Indicate the corresponding rationals by a tilde.
For $i=2Na+j$ and $i'=2Na'+j'$ put
\begin{equation}\label{eq:integer}
 \begin{split}
 t'&=\widetilde z_a\widetilde z_{a'}
      +\widetilde r_a\widetilde r_{a'}\,
          \widetilde{\cos}(\pi(j-j')/N),\\
 M_{ii'}&=\left\lfloor
  T_0\,\widetilde\omega_i\widetilde\omega_{i'}\,\widetilde k_N(t')
           \right\rfloor .
 \end{split}
\end{equation}
All operations in this definition are rational, including for
negative entries. Equation \eqref{eq:directions} fixes the settings
exactly. Only the coefficients in \eqref{eq:integer} use the
approximations.

\begin{calculation}\label{calc:matrix}
The tabulated errors are at most $1/S_0$. On $[-2,2]$ both
$|k_N|$ and $|k_N'|$ are bounded by $2^{32}$.
\end{calculation}

\begin{proof}
The two checks are \word{quadrature.py} and \word{confirm.py}.
We detail the error accounting.

\emph{Kernel.} In the basis $(2j+1)P_j$, multiplication by
$t$ sends $v$ to a vector with $j$th entry
$(jv_{j-1}+(j+1)v_{j+1})/(2j+1)$, omitting the first term
at zero. One program builds the products $P_l F_N$ by this
operation and the three-term recurrence for $P_l$. The other
computes the moments of order $2j+1$ from the inner products of
$t^j F_N$ and $t^{j+1}F_N$. It uses the recurrence to obtain
monomial coefficients, whereas the first uses Rodrigues'
formula. Both compute \eqref{eq:kn} over the rationals and
check the bounds on the polynomial and its derivative by
summing absolute monomials at $2$. In particular
$b_1=4196350/4196353$.

\emph{Latitude.} For isolation integer $a_0$ use the interval
$[(a_0-1)2^{-192},(a_0+1)2^{-192}]$. The intervals are positive,
strictly separated and ordered. A sign change in every interval
therefore accounts, by reflection, for all $N$ roots.
The first check evaluates the Legendre recurrence at both endpoints
with scale $2^{246}$ and one floor per step. For a sequence with
one unit error, the quantity
\[
  e_j^2+e_{j-1}^2-2t e_j e_{j-1}
\]
is nonincreasing after that step. Indeed
$e_{j+1}-t e_j=j(t e_j-e_{j-1})/(j+1)$ in the subsequent
homogeneous recurrence. In particular $|e_{j+1}|\le|e_j|+1$.
Superposition bounds the error in either final polynomial by
$N(N+1)/2$ scaled units. Over the interval
$|P_{N-1}'|\le N^2$, for example by expanding the derivative
in Legendre polynomials of lower degree and using $|P_j|\le1$.
This encloses the weight in \eqref{eq:directions} by integer
comparisons.

The second check uses $R_j=P_j/P_{j-1}$ with
\[
 R_1=t,\qquad R_j=\big((2j-1)t-(j-1)/R_{j-1}\big)/j .
\]
It checks by directed rounding on a $2^{-244}$ grid that every
denominator through the last step avoids zero on the interval.
The recurrence is increasing in both arguments on each such
branch. It checks opposite endpoint signs of $R_N$, and bounds
$|P_{N-1}|$ by multiplying enclosures of the preceding absolute
ratios. Both programs bound the radial coordinate by squaring.

\emph{Azimuth.} One check starts at angles zero and $\pi/2$,
then uses the half-angle identity with outward integer square
roots at scale $2^{224}$, reflecting double angles when needed.
The second uses Machin's identity with $48$ alternating terms
per arctangent, giving $\pi$ to within $2^{-170}$.
The corresponding angle after two floors differs by fewer
than three units at scale $2^{170}$. It sums the cosine
series through degree $90$. For an angle below $2$ the first
term recursion has multiplier at most $2$, and all subsequent
multipliers are at most $1/3$. Every term error from the floors
is below two units and the series remainder is below one unit
since $2^{262}<92!$. The program allows $200$ units, including
the uncertainty in the angle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:result}]
All table entries used as coordinates, cosines and weights have
modulus at most one after scaling. Thus the dot product error
is at most $5/S_0$ and the product of weights changes by at most
$2/S_0$. In particular $|t'|\le2$. The error from the six
monomial coefficients on this interval is bounded by
$2^{12}/S_0$. Each entry of \eqref{eq:integer} consequently differs
from $T_0 M^0_{ii'}$ by less than
\[
 1+\frac{T_0}{S_0}(7\cdot 2^{32}+2^{12})<2 .
\]
There are $2^{44}$ entries. The total error in any sign score
or in the coordinate score is below $2^{45}$. Equations
\eqref{eq:ideal} and \eqref{eq:tap} give \eqref{eq:Q}.
Integrality of $C(M)$ and Theorem~\ref{th:sphere} give
\eqref{eq:C}. Subtracting the two rational expressions yields
\eqref{eq:gap}. The visibility $173/250$ therefore exceeds
$C(M)/Q(M;u,u)$.
\end{proof}

\appendix
\section{Verification of the graph comparisons}\label{app:atlas}

We describe the calculations in \word{primary} and
\word{independent}. Their only common numerical inputs here are the
records. The first uses interval arithmetic with binary64 centres
and integer convolutions. The second uses dyadic intervals,
a discrete Fourier transform with proved alias bounds, and a
different harmonic basis and ordering. Its floating-point proposals
for square roots and an inverse must pass integer tests.

\subsection{Scales and positive prices}
A record begins with $p,n,l,j_0,k_0$, the sizes of three angular
series and a convolution cutoff. It specifies the nontrivial
coordinates $(a',0,c,d')$ of the centre in units of $10^{-9}$,
the radius $\rho$, threshold $d$ and blend $\theta$ in units of
$10^{-6}$, and $\epsilon_0,\tau_0$ in units of $10^{-9}$.
The entries of $\ell$ and the real and imaginary parts of the
angular coefficients have divisor $2^{46}$. Negative frequencies
are obtained by conjugation. More precisely, the series of each
party encode the odd orders $1,\ldots,2n_a-1$ of $\alpha_i$,
and the even orders from zero through $2n_l,2n_g$ of
$\lambda_i^{\rm ang}$ and a trial reciprocal $G_i^0$, respectively.
The pair at order zero has imaginary part zero.

We use the sum of absolute real and imaginary parts to majorize a
coefficient modulus when convenient. The sum for the entire series
of $\alpha_i$ is checked below $3/2$. A positive lower bound
$h$ on $\lambda_i^{\rm ang}G_i^0$ is obtained by subtracting
the absolute sum of the nonconstant coefficients from its mean.
Both factors must then be positive since $\lambda_i^{\rm ang}$
has positive mean and neither factor can vanish. Set $G_i=G_i^0/h$.
Thus the test $\lambda_i^{\rm ang}G_i\ge1$ holds on the full circle.
For the primitive take the reciprocal of a positive lower bound
for $\cos\alpha_i$. One may use $1-\norm{\alpha_i}_\infty^2/2$
with the coefficient bound, or subtract the nonconstant
coefficient sum and tail from the mean of the cosine.

\subsection{First Fourier calculation}
Write $P_j^*(\phi)=e^{\ii j\alpha_i(\phi)}$. In the first
implementation, multiply Laurent series by integer convolution
at scale $2^{55}$. Round real and imaginary parts to nearest
after each product, including the division by an integer in the
Taylor recurrence. Charge one unit per retained complex coefficient
and the absolute sum of the discarded coefficients before rounding.
These are uniform errors. The first phase uses the Taylor polynomial
through degree $27$ with remainder below $2^{-80}$, since
$(3/2)^{28}/28!<2^{-80}$. At Horner step $j$ multiply the old
error by the bound on $|\alpha_i|/j$ before adding the new error.
For multiplication of phases with errors $e,f$ the input error
costs $e+f+ef$, since the exact phases have modulus one.
Uniform bounds are used through order $12$. For orders $13$ to
$22$ multiply two lower phases of orders at most $11$. Only
individual low coefficients of their product are needed for the
Gram matrix, so truncation after that product has no effect on
the coefficients used. The code checks every required index.

For the direct computation of \eqref{eq:radial} expand $P_l$
by Rodrigues' formula and substitute the two exponential
expressions for sine and cosine. We spell out a shortcut in
\word{lift.hpp}. Fix a longitude frequency $a$ of a component
of $T$. Let $d_j$ be its coefficient of $e^{\ii j t}$,
$j$ odd. Then $d_{-j}=(-1)^{a+1}d_j$ by reflection.
The truncated phases preserve this reflection because truncation
is symmetric and rounding commutes with conjugation and sign
change. Define
\[
 R_b=\sum_{j>2b}d_j,\qquad
 h_b=2\sum_{j>2b}\widehat q_0(j)\qquad (b\ge0)
\]
where $\widehat q_0$ uses $t$ as argument. At even $a$ the boundary
coefficient vanishes and the quotient coefficient of $e^{2\ii bt}$
is $2\ii R_b$. At odd $a$ the boundary coefficient is $2R_0$
and the quotient coefficient is $2\ii(R_b-h_b R_0)$.
This follows by multiplying the quotient by $\sin t$ and
telescoping the odd coefficients. In the odd case the value at
$b=0$ is zero since $q_0(0)=1$. Use the two reflections to
recover all other coefficients. For the primitive the first
calculation uses the recurrence
\[
 J_0^{(k)}=\frac{u(1-u^2)^k+2kJ_0^{(k-1)}}{2k+1},
 \quad J_0^{(0)}=u,\qquad
 J_2=\frac{J_0-u(1-u^2)^{k_0+1}}{2k_0+3}
\]
where the superscript denotes the exponent in the integrand.

\subsection{Second Fourier calculation}
Use dyadic endpoints at scale $2^{52}$ with signed integer floors
and ceilings on products and quotients. Square roots are checked
by squaring integers. For the radial factors use the associated
Legendre recurrence in degrees $i$. On the diagonal the multiplier
from the previous diagonal is $-(2i-1)\cos\theta$. For $i>m$
the two preceding factors have multipliers
$(2i-1)\sin\theta/(i-m)$ and $-(i+m-1)/(i-m)$.
Before normalization, removing the common phase
$\ii^{i-m}$ and multiplying by $4^i$ gives integer Laurent
coefficients. Divisibility at each step is checked. The program
forms both positive and negative meridian orders explicitly
using Section~\ref{sec:radial}. It computes the $J_a$ by the
binomial expansion of $(1-u^2)^{k_0}$. In the hemisphere
integral a zero-frequency primitive at the pole would give
$\pi/2$. In the second calculation this term occurs only at
$m=0$, multiplying a purely imaginary coefficient at meridian
frequency $\pm1$ since $l$ is odd. It contributes zero to the real
part and can be omitted.

To enclose the angular coefficients on a finite mesh, let
$\alpha_i=\sum a_m e^{\ii m\phi}$. Take $R=1+1/b$, $b=8$
or $16$, and $q=6$ or $12$, respectively, so $R^q>2$.
On the two lines $\Im\phi=\pm\log R$ one has
\[
 |\Im\alpha_i|\le A=\sum_{m>0}|a_m|(R^m-R^{-m}).
\]
Use an upper bound for $A$, rounding the powers outwards on a
$2^{-28}$ grid, and put $h=\lceil33 A/2\rceil$.
Since $\log 2>2/3$, contour translation gives
\[
 |\widehat{P_j^*}(k)|\le
 \begin{cases}
  2^h R^{-|k|},& |j|\le11,\\
  2^{2h}R^{-|k|},& |j|\le22.
 \end{cases}
\]
For the lower phases retain $|k|<M=q(h+64)$. The sum of the
omitted moduli is below $34\cdot2^{-64}<2^{-58}$.
Take an FFT length $N$ which is a power of two at least
$\max(2M,q(2h+64)+2n_g+22)$ and at most $4096$.
Then all coefficients aliasing into the lower retained band
lie in that tail. For the higher phases only $|k|\le2n_g+22$
is used, so the same error bound follows from the second line.
The sampled coefficients are therefore valid with this extra
allowance, with a separate tail for the continuous function.

For detail on rounding, here take a unit to mean $2^{-60}$.
The program reduces angles to distance at most $\pi/4$ from
a multiple of $\pi/2$ with $\lfloor2^{60}\pi\rfloor
=3622009729038561421$. The reduced argument error is below one
unit. Horner evaluation of the exponential through degree $29$
for an argument of modulus at most $3/2$ costs less than five
units. Indeed each nearest rounding costs less than one in complex
modulus, propagated by a total factor at most $e^{3/2}$, and
the Taylor error is bounded by $(3/2)^{30}/30!$.
Thus roots of unity cost at most six units. Forming the angle
$\alpha_i$ from these roots uses its coefficient norm below
$3/2$ and one final rounding. Its exponential costs at most
$15$ units. Repeated multiplication through order $22$ gives
error below $360$ units, using
$E\mapsto(1+15\cdot2^{-60})E+16$.
Each normalized butterfly uses one such root of unity, one
rounded complex product and a halving. The exact intermediate
values have modulus at most one, so
$E\mapsto(1+6\cdot2^{-60})E+5$ bounds one level. There are
at most twelve levels. In units of $2^{-52}$ the code allows
ten for each component including aliasing, and one for the
remaining uniform phase tail. The sums in \eqref{eq:cap} use all
required modes of $e^{2\ii\alpha}$ or charge the same absolute
tail for those outside the band.

\subsection{Propagation to the grid}
For either program let $F$ be the finite approximation to one
phase and $\delta$ a uniform bound on the difference. Its error
at any individual Fourier coefficient is at most $\delta$.
For the boundary terms one can use Parseval on the finite
polynomial and add the uniform error to its $L^2$ norm before
squaring in \eqref{eq:cost}. For a radial component with
meridian coefficients $p_j$ the phase errors contribute at most
$\sum_j |p_j|\delta_j$ at the boundary. For its quotient $Y$
multiply this by $2(2d+1)$ with $d=\max(k_0,5)$. Indeed the
coefficients of $(e^{\ii jt}-q_0)/\sin t$ have modulus at most
two by the telescoping formula and $0\le h_b\le1$.
For $P_i$ in the primitive use the real and imaginary parts of
$P_1^*$ and $h_i^2=(1-\Re P_2^*)/2$. Multiply each error by
the absolute coefficient sums of its radial factor and its angular
price. This accounts for all the preliminary uniform errors.

On top of these allowances, each calculation adds the absolute
coefficient sum outside \eqref{eq:grid} in the finite polynomial.
The independent program evaluates the two grid sums as interval
matrix products. For a product of midpoints $a,b$ with radii
$r,s$, the terms in the error are $|a|s+r(|b|+s)$. It can use
the same upper bounds on filter entries and their radii in every
row. In both calculations rounding of the grid controls costs
at most the largest entry radius in each output column, by
positivity and the partition of unity.

\subsection{Inverse bounds}
Let $U$ be a symmetric approximate inverse of $S$. Both programs
bound $\eta=\norm{US-I}_\infty$ or $\norm{SU-I}_\infty$ in
maximum absolute row sum. They require $\eta<1$ and use
\[
 \norm{S\inv-U}_2\le\norm{S\inv-U}_\infty
                 \le \frac{\eta\norm U_\infty}{1-\eta}=:e .
\]
The first comparison uses symmetry. The second follows by the
geometric series. Since $S$ is obtained from
$\diag(\KK\inv,0)$ by subtraction of a positive semidefinite
matrix, at most $78$ eigenvalues can be positive. Each program
checks positive definiteness of $U-eI$ on a subspace of dimension
$78$. This proves the required inertia, and $U+eI$ with upward
diagonal rounding gives the upper matrix $E$. Both use interval
elimination with positive pivots, also for the upper bound on the
last four coordinates.

The first program uses direct party coordinates, testing on
the positive eigenspace of $\KK$. The second uses the two columns
of the change of basis $\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$
in party space, acting as the identity on the six constraints.
This is a congruence on $S$. In particular the two diagonal
entries of the unperturbed matrix for a harmonic are
$2/\lambda_l,-2/\lambda_l$. The inverse bound is transformed
back by the reverse congruence before pricing the rows.

\subsection{Binary64 enclosures}
The first check uses round-to-nearest binary64, without contracted
operations or reassociation. The interval routines have form
$x\pm r$. With $u=2^{-53}$, a centre operation with result $v$
has rounding error at most $2u|v|+2^{-1074}$ for finite normal
or subnormal results. The radius for a sum is obtained by
adding the radii and the centre error. For products use the
formula above. For a quotient of $a\pm r$ by $b\pm s$ use a
positive lower bound $d$ on $|b|-s$. The perturbation around
$a/b$ is at most $(r+|a/b|s)/d$. The implementation uses
$|v|$ in place of $|a/b|$ with the inflation below and adds the
centre error. A square-root estimate $v>0$ uses the residual
bound $|a-v^2|/v$ with the full input interval. An upper square
root can instead be checked by squaring an enlarged value.

Outward rounding adds $2^{-48}$ times the absolute value and
$2^{-960}$, or subtracts them for a lower bound. The short
nonnegative radius expressions have fewer than sixteen elementary
operations between inflations. The margin covers their relative
error, including conversions and the quotient substitution,
since $(1-u)^{-20}<1+2^{-48}-2u$. The absolute pad covers
underflow. In the quotient numerator an extra pad is included
before division. Long sums are enclosed at each operation,
except for the matrix product specified below. The grid
exponentials use a degree-$52$ Taylor polynomial on arguments
of modulus at most $7$, with remainder below $2^{-78}$.
Machin's formula with $36$ odd terms per arctangent uses an
additional $2^{-154}$ per arctangent.

\subsection{Pair products and charges}
Each grid row has only $84$ potentially nonzero coordinates,
including the six shared coordinates. Put $G_j=Y_j E$.
In the first check $\max|Y_{jk}|\le64$ and
$\max|E_{ij}|\le32$ are checked on the stored centres.
The $84$-term product has error less than $2^{-26}$ per
entry, since
\[
   84\cdot64\cdot32\,\frac{168u}{1-168u}<2^{-27}
\]
and the subnormal allowance is negligible even in the larger
bound. This error is included in all uses of $G_j$.
In the second calculation the corresponding product is
accumulated at scale $2^{104}$ before flooring, with error
$2^{-52}$. Both require the resulting centres to have modulus
at most $64$.

For a pair use the $84$ active coordinates of the second row.
Round $Y_j$ to the nearest multiple of $2^{-21}$, and $G_i$
to the same grid in the first check or a $2^{-22}$ grid in the
second. Let $a,b$ be the half-steps for $Y,G$ respectively,
$\delta$ the error in $G$ before rounding, and $M_Y,M_G$ upper
bounds on the relevant absolute row sums before rounding.
The cross product is bounded from above by the rounded dot
product plus
\begin{equation}\label{eq:tolerance}
        (b+\delta) M_Y+a(M_G+84b).
\end{equation}
The two programs use units $2^{-19}$ and $2^{-22}$ for the
upper price of the interaction. The $84$ signed products in
the dot sum have modulus at most $2^{55}$ each. Thus the
absolute sum is below $2^{62}$. Modular $64$-bit accumulation
followed by signed conversion in C++20 recovers it exactly.

One unsigned $32$-bit word per vertex encodes the two proposal
numbers. A nonzero half-word $h$ represents
$(1024+(h\bmod 1024))2^{\lfloor h/1024\rfloor-58}$,
with zero encoded separately. Use the lower half as $u_i'>0$
and the upper half as $\tau_i$ rounded to a multiple of $2^{-19}$.
In the first check the two directed prices split an integer
upper bound on the interaction into one proposed integer and
its exact complement. The diagonal uses the ceiling of half the
bound. The second program uses the exact ratio
$u_j'/(u_i'+u_j')$ and rounds each positive contribution up.
For \eqref{eq:rowcost} it suffices to round $b_j'$ down on
a $2^{-23}$ grid in the first check and a $2^{-24}$ grid in
the second. The mass caps are rounded up to multiples of
$2^{-34}$ and $2^{-36}$, respectively. Both calculations
allow the full mass on any row with positive excess as in
\eqref{eq:check}. The powers of two in all these scalings
affect only the strength of the test. The final comparison is
against an exact rational number.

Here are size bounds for the long integer accumulations. In the
first calculation the modulus of the rounded interaction is at
most $84\cdot64^2\cdot2^{19}+10^6+1$. Even allowing twice this
bound plus one for a directed share and
$(10^5+512\cdot64)2^{19}+2$ for its correction, the charge
is below $2^{39}$. The aggregate cap is at most $8\cdot2^{34}$
and the initial absolute row cost is at most $10^5\cdot2^{53}+1$.
Hence the row totals and final weighted penalty are below $2^{76}$
and $2^{113}$ in modulus.

In the second calculation the inverse residual has accumulators
bounded by $(162\cdot180\cdot32+1)2^{104}<2^{124}$. For
$Y_j E$ the corresponding bound is $84\cdot2^{116}<2^{123}$.
The checked scaled row sums in \eqref{eq:tolerance} fit in a
signed $64$-bit word at scale $2^{52}$, so $M_Y,M_G<2048$.
This gives at most $3073$ units of tolerance at scale $2^{22}$.
Thus the interaction has modulus at most $84\cdot2^{34}+3073$.
The correction has modulus at most $2^{37}+2^{33}$ from
$\tau_i\le512$, $|b_j'|\le64$ and the checked error allowance.
The sum of the two integer weights is below $2^{61}$.
The numerator before division is therefore below $2^{102}$
in modulus. With aggregate cap at most $8\cdot2^{36}$ and
initial absolute row cost below $2^{69}$, the corresponding
row totals and final penalty are below $2^{82}$ and $2^{121}$.
These bounds allow signed $128$-bit arithmetic.

\section{Checks for the latitude variations}\label{app:latitude}

For reproducibility we collect the numerical inequalities used
in Section~\ref{sec:latitude}. The radial formulas and error
allowances follow \cite{Stat}. The new records use the same
rational tests with the two additions in \eqref{eq:penalty} and
the tangent correction in \eqref{eq:bern}. Both additions are
rational before any matrix rounding.

\subsection{Data and matrix comparisons}
In \word{laws.json} the nodes and bounds have divisor $10^6$.
The other numerical fields apart from indices and periods have
divisor $10^{18}$. The fields \word{price}, \word{tax},
\word{whole}, \word{edge} are $c,\gamma,\delta,\kappa_0$ of
\eqref{eq:force}. The fields \word{weights}, \word{gamma},
\word{mean} are $U$, the diagonal of $\Gamma$, and $N_0$.
The velocity entries are Bernstein coefficients in the affine
coordinate increasing from zero to one on each knot interval.
The \word{lagrange} and \word{center} entries give $\lambda$ and
the expansion point $a$ of the tangent. For zero price the
expansion point is immaterial. The array \word{rows} has indices
$(i,e,p,j)$ in \eqref{eq:line}, and \word{ceiling} bounds the
integrals in that comparison summed at fixed $i$. The triangles
have entries $(i,j,k,e,f,p,q,\text{weight})$. All weights and
mean matrices are checked for the required signs or symmetry.
The last group uses the data of \cite{Stat} for $s\ge0.1$.

An error of at most $h$ per entry of a symmetric matrix of order
$n$ costs at most $nh$ on its diagonal, by Cauchy--Schwarz. To
check \eqref{eq:modal}, set $w=\bar G\xi$ so that the inverse
disappears. The first program lowers $R_m^\epsilon+T$ by entrywise
flooring in units of $10^{-26}$ and subtracting $2n$ units on
the diagonal. This also pays the angular errors below. It rounds
the signed $12$-dimensional harmonic matrix up and adds $12$
diagonal units. In the constrained mode it eliminates $(x_m)_0$
using $\varrho_0=1$. The other program floors at scale $10^{25}$,
subtracts $3n$ diagonal units and uses the exact harmonic matrix.
In the constrained mode it adds $10^{11}\varrho\varrho\tr$ to
the right side, which vanishes on the constraint. At order zero
the angle sums are rational. The first check rounds
$N_0-S_0^+$ up with $2n$ additional diagonal units, whereas the
second retains the exact values. For \eqref{eq:bern} both lower
the residual matrix by taking floors and subtracting $n$ diagonal
units.

One positive definiteness test uses successive positive pivots,
flooring the entries after each Schur complement and subtracting
its dimension on the diagonal. This gives lower matrices, so
positivity of the final pivot propagates back. The other constructs
an integer triangular factor $L$ of an approximation to a positive
multiple $A$ of the tested matrix. After exact subtraction it
verifies that $A-LL\tr$ has positive diagonal entries exceeding
the sums of the absolute off-diagonal entries in their rows.

\subsection{First radial and row calculations}
Write $d_0=1+t^2$. After clearing denominators the first check
uses nonnegative Bernstein coefficients on each span for
\eqref{eq:force}. The primitive multiplied by $b_0$ is needed
only on the first span. For $b_0=p_0(t)/d_0$ the density is
$2p_0(t)(1-t^2)/d_0^3$. Bound $d_0^{-3}$ above by
$\sum_{j=0}^{16}(-1)^j\binom{j+2}2 t^{2j}$, using the sign of
the Taylor remainder.

The first program uses $P_l(z)$ for even angular orders and
$-rP_l'(z)/l$ for odd ones. Over the six odd degrees these are
bases of the spaces in Section~\ref{sec:latitude}. After taking
$d_0^{13}$ as common denominator for $b_*$, the required Gram
moments are
\[
 \int_a^b t^{j-1}(1-t^2)d_0^{-27}\dd t,\qquad 0\le j\le128 ,
\]
with $j=0$ unused at $a=0$ since the numerators vanish there.
For $I_{j,p}=\int_a^b t^j d_0^{-p}\dd t$ use
\[
 I_{j,p}=I_{j-2,p-1}-I_{j-2,p},\qquad
 I_{0,p}=\frac{[t d_0^{1-p}]_a^b+(2p-3)I_{0,p-1}}{2p-2}
\]
for $j\ge2,p\ge1$ in the first recurrence and $p>1$ in the
second. Powers, $\arctan t$ and $\log d_0$ suffice at the base.
For $a>0$ the $j=-1$ primitive for $p\ge1$ is
$\log t-\frac12\log d_0+\sum_{k=1}^{p-1}d_0^{-k}/(2k)$.

These computations use scale $2^{640}$. For $0\le h\le1/2$
the first $328$ odd terms for $\arctan h$ and
$\operatorname{arctanh}h$ leave less than one unit each.
Floors in evaluating powers cost at most two units per power
and at most three per summand, by contraction. For $t>1/2$
subtract the arctangent at $(1-t)/(1+t)$ from $\pi/4$ and
use $\pi/4=4\arctan(1/5)-\arctan(1/239)$.
For logarithms remove a factor $2^j$, $|j|\le16$ as checked,
and use $\log h=2\operatorname{arctanh}((h-1)/(h+1))$ on
$[1,2]$. This gives a base allowance of $2^{18}$ units including
endpoint differences. The first recurrence branches at most $65$
times along any path. Reducing the denominator power costs at most
$27$ additional floors along each path without amplification.
Thus $2^{116}$ units per moment suffice. If $B$ bounds each
numerator's absolute coefficient sum, the check requires
$B^2\cdot2^{116}\cdot10^{36}<\gamma 2^{640}$ on that piece. After the
final floors, adding twice the matrix dimension in units of
$10^{-36}$ to the diagonal per piece gives an upper Gram matrix.

For the weights and the integrals in \eqref{eq:line}, use
the primitive in $z$ for $(a+bt+ct^2)/d_0$,
\[
 \tfrac12(a+c)z+\tfrac14 b z^2+
        \tfrac12(a-c)(zr/2+\arctan t).
\]
Here $87$ odd terms at scale $10^{48}$ with $4000|a-c|$ units
of allowance cover the two arctangent endpoints. For positive
parts first test the three quadratic Bernstein coefficients.
If necessary, clear denominators and enclose the square root of
the integer discriminant using integer square roots at scale
$2^{72}$. Treat repeated roots and linear equations exactly.
On uncertain root intervals charge twice their width times
the absolute coefficient sum, since $\dd z/\dd t\le2$.
On the other intervals integrate with the known sign and round
the upper charges up in units of $10^{-29}$.

\subsection{Independent radial and row calculations}
The other calculation expands $k$ in powers of the dot product
and uses the monomial bases in Section~\ref{sec:latitude}.
On $[a,b]$ put $u=(b-t)/(b-a)$. Of the three active quadratic
numerators of the radial functions the outer two are multiples of
$u^2$ and $(1-u)^2$. The partition identity supplies the middle
one. The program tests the signs and the two reproduction identities
for height and radius.

With $W=(b^2-t^2)/(1+b^2)$ and
$\rho_0=(b^2-a^2)/(1+b^2)\le1/5$ use
\[
 d_0^{-p}=(1+b^2)^{-p}\sum_{j\ge0}\binom{p+j-1}j W^j .
\]
Through term $J$ add the tail bound
$2\binom{p+J}{J+1}\rho_0^{J+1}$ inside this expression.
The ratio after the first omitted term is below $1/2$ for
the parameters used. Rounding coefficients upwards in Horner
evaluation gives an upper polynomial because both $u$ and $W$
are nonnegative.

For Gram matrices take $(p,J)=(27,119)$ at scale $2^{288}$.
If $a>0$ expand $1/t=b^{-1}(1-\lambda u)^{-1}$ with
$\lambda=(b-a)/b\le3/5$. Through degree $256$ charge the
geometric remainder $\lambda^{257}/(1-\lambda)$ times the
absolute coefficient sum of the upper polynomial, with the
same factor $b^{-1}$. If $a=0$, cancel $1-u$ in each moment
component and leave one factor $1-u$ in the weight.
Increasing the scalar weight increases the integral of an outer
product in the matrix order. For a final weight polynomial of
length $J'$ the integrated moment sums incur at most $J'$ units
from flooring. The test $B^2 J'\cdot10^{34}<\gamma 2^{288}$ gives
the previous diagonal prescription, now in units of $10^{-34}$.

For the primitive in \eqref{eq:force} use $(3,40)$ and cancel
the vanishing factor at zero on the first span. Translate the
resulting polynomial to sixteen subintervals, bisecting further
as necessary. On each rescaled unit interval the constant plus
all negative coefficients bounds the polynomial below.
For the row charges take $(3,88)$ at scale $2^{188}$.
Bisect the quadratic Bernstein controls until signs agree or
the width is $2^{-36}$. Bound the positive part on a remaining
uncertain interval by its largest positive control times the
width and $2(b-a)$. On positive pieces integrate the upper
polynomial. For a monomial of degree at most two against a weight
of length $J'$, Horner evaluation of the primitive on $[0,1]$
costs at most $2J'+2$ units per endpoint. The check uses
$4J'+10$ times the absolute coefficient sum for their difference.

\subsection{Angular and polygon calculations}
For the angle coefficients in $S_m^\epsilon$ the first check
uses Taylor expansion of cosine through degree $128$ at scale
$10^{48}$. The $87$ odd terms in Machin's formula give a
$\pi$ error below $5300$ units and the phase error is below
$10602$ units. The remainder costs less than one unit since
$10^{48}\cdot 7^{130}<130!$. There are $65$ floors. For
$\theta=2\pi m/P$, $1\le m<P$, both $\theta$ and its approximation exceed $1/25$.
Using $\mu_m^2=2(1-\cos\theta)/\theta^2$ gives error below
$10^{10}$ units in the product of a cosine with $\mu_m^2$.
The coefficient sums after division by the two radial weights
are checked with allowance $10^{11}$ units to give error below
$10^{-26}$ per entry.

The other program brackets $\cos(2\pi/P)$ as the largest root
of the Chebyshev polynomial of degree $P/4$. Only this root
lies in $[1-32/P^2,1]$ since
$1-\cos(2\pi/P)\le20/P^2$ and $1-\cos(6\pi/P)\ge72/P^2$.
After $190$ bisections use $|T_j'|\le j^2$, giving cosine
error at most two units on scale $10^{45}$.
Use $83$ odd terms in $\pi/4=\arctan(1/2)+\arctan(1/3)$.
The squared multiplier error is below $10^6$ units since
the nonzero phase exceeds $1/20$. The normalized coefficient
sum for each party code in one entry is at most $10^7$ as
checked, giving error below $10^{-28}$ per entry.
Both programs use exact values at zero.

For \eqref{eq:spectral} the infinite tail follows from contraction
of $A_x(u,v)=u^2+v^2-2xuv$ for consecutive Legendre values,
as in Calculation~\ref{calc:matrix}. For $|x|<1$ the future
values have absolute value at most
$\sqrt{A_x(u,v)/(1-x^2)}$. Zero angles are kept exact.
The first check uses scale $2^{92}$ and angles below $\pi/2$,
with cosine through degree $46$ and $\pi$ truncated to $29$
decimal places. The cosine error is below two units. The computed
Legendre values have modulus below two, so a recurrence step
costs at most nine units. Since $1-x^2>0.01$, contraction gives
$100l$ units at degree $l$ through $3585$. Enlarging the final
quadratic by $\lfloor 2^{184}\cdot10^{-16}\rfloor$ squared units
covers the propagated errors.

The second computation uses $c_i=4^{-i}\binom{2i}i$ and
\[
 P_l(\cos\theta)=\sum_{i=0}^l c_i c_{l-i}\cos((l-2i)\theta),
\]
by factoring the generating function. At scale $2^{108}$ allow
one unit for $c_i$ and $1000$ for cosine reduced to the first
quadrant. After the first step Taylor multipliers are at most
$(\pi/2)^2/12$ and the tail after degree $56$ is below one
unit. Allow $2000(l+1)$ units for the sum through degree $4095$.
Increasing the final quadratic by $10^{-18}$ covers the last
two polynomial errors and the cosine error. In both tests,
summing the tail bounds with absolute weights and retaining the
constant terms gives the required comparisons above the cutoff.

\section{Reproduction and scope}\label{app:reproduction}

The accompanying archive contains the numerical records, two
verification paths, and the specification of the integer matrix.
Use Python 3.11 or later with its standard library and a C++20
compiler supporting $128$-bit integers. From the ancillary
directory run
\begin{center}
\texttt{python3 -ESB verify.py}
\end{center}
for the full calculation. The verifier builds the programs from
source. No optimizer, downloaded moment table, remote service
or saved matrix inverse is required. The argument uses the sign
bounds proved here and the elementary spherical harmonic and
quadrature identities, independently of the local model estimate
in \cite{Band}. The latter supplies only the other end of
\eqref{eq:interval}.

The manifest \word{SHA256SUMS} covers the $38$ ancillary inputs,
including source and instructions. Its SHA-256 digest is
\begin{center}
\small\texttt{6d7572c1fad9b3d6e7aa46321c8adf355763aba590a8df5550c3e08a7bf9ead6}
\end{center}
The option \texttt{-\kern0pt-entry 4190208 4192256} returns the coefficient
$-192398034936$. The indices use \eqref{eq:directions} and start
at zero. The two formulas for an entry use scaled integer
polynomials and rational Horner evaluation. The full calculation
compares their outputs, including the floor at negative values.
These examples exercise the entry formula. The error bound for
all $2^{44}$ entries follows from the uniform comparisons of
Section~\ref{sec:finite}.

The measurement count is large. This construction addresses
existence for a finite menu. It does not seek a minimal experiment
or an optimum noise margin. All settings are ordinary binary
projective measurements and the proof uses no conditioning on
outcomes. The exact critical visibility within \eqref{eq:interval}
remains undetermined.

\section*{Contributions}
Nazeeh Abdul-Hadi selected the visibility and physical question,
specified the verification requirements and directed the change
from a restricted local construction to a different approach.
OpenAI Codex contributed mathematical derivations, numerical
searches, independent arithmetic implementations and drafting.
Five bounded reviews in separate Codex contexts examined the
graph comparisons, the latitude argument, the two arithmetic paths
for the graphs and the finite transfer. The order-three equivalence is due to Ac\'{\i}n, Gisin
and Toner. The proof uses Pokutta's regular polygons and positive
transfer and the earlier kernel, weights and velocity tests
specified in Sections~\ref{sec:result} and~\ref{sec:latitude}.
The simultaneous angular penalties, boundary elimination,
positive two-angle transfer for the residual interactions and
unrestricted sign calculation are the main steps of the present
argument.

\end{document}